\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[margin=29mm,top=26.5mm,bottom=26.5mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,68,84}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\allowdisplaybreaks[2]
\newtheorem{prop}[thm]{Proposition}
\newcommand{\PP}{\mathbb P}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\Pois}{\operatorname{Pois}}

\newcommand{\emp}{\varnothing}

\renewcommand{\paragraph}[1]{\par\smallskip\noindent\emph{#1}\enspace\ignorespaces}
\newcommand{\Prb}{\mathbb P}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\numberwithin{equation}{section}

\hypersetup{bookmarksnumbered=true,pdfauthor={Elena Boguslavskaya},pdftitle={The first threshold and the limiting value in Robbins' minimum rank problem}}
\title[The first threshold and value in Robbins' problem]{The first threshold and the limiting value\\ in Robbins' minimum rank problem}
\author{Elena Boguslavskaya}
\address{Department of Mathematics, Brunel University of London, Uxbridge UB8~3PH, UK}
\email{elena.boguslavskaya@brunel.ac.uk}
\date{26 December 2026}
\begin{document}
\begin{abstract}
In Robbins' full-information stopping problem one must select an
observation without recall so as to minimise its expected final rank.
We use stochastic transport calculus to study the effect of rejected
observations in the planar Poisson model. Translating all rejected
heights by the same amount gives the derivative
$1-\mathbb E[\tau C]$ of the optimal expected cost, where $\tau$
and $C$ are the optimal selection time and final rank. For a single
rejected height $x$, the sensitivity $q(x)=-j'(x)$ of the optimal
value $j(x)$ is a probability density whose tail mass and tail first moment determine
the initial acceptance threshold $b$ and limiting value $V$.
We construct a stopping rule that retains information about the
interval containing a rejected observation. A conditional change of
coordinates restores uniform order statistics after each further
rejection. Evaluating the rule and combining sensitivity and
continuation estimates gives the computer-assisted bounds
$1.682934045841<b<1.687790904771$ and
$2.303310003551<V<2.307044521245114$.
We also bound the scaled first acceptance threshold in finite samples.
\end{abstract}
\maketitle
\section{Introduction}
Three independent uniform draws from $[0,1]$ are shown to us one at a
time. We must choose one, and we want the smallest possible expected
rank. We have rejected $0.7$ and are now offered $0.6$. Should we accept?
Would our answer change if the first draw had been $0.9$?

In either case the expected rank of $0.6$ is $1.6$, since only the last
draw can beat it. If the first score was $p>0.6$, the expected rank of
the last draw is $1+(1-p)+(1-0.6)=2.4-p$. Thus we accept after $0.7$
and continue after $0.9$.

Use the same last draw in both games. Moving the rejected score from
$0.7$ to $0.9$ improves the rank of that draw by one precisely when
it falls between the two scores, apart from ties. This lowers the
expected cost of waiting by $0.2$. The optimal expected cost falls by
only $0.1$, from $1.6$ to $1.5$. How much of a change in rank survives
the decision when there are many draws left?

\subsection{The problem and its history}
Let $X_1,\ldots,X_n$ be independent observations from the same known continuous
distribution. At time $i$ the observer sees $X_i$ and must accept it or reject
it irrevocably. Exactly one observation must be selected. With rank one assigned
to the minimum, the problem is to determine
\[
 R_i=1+\sum_{k\ne i}\ind_{\{X_k<X_i\}},\qquad
 V_n=\inf_{\tau\le n}\E R_\tau,\qquad V=\lim_{n\to\infty}V_n ,
\]
where $\tau$ is a stopping time for $\mathcal F_i=\sigma(X_1,\ldots,X_i)$. The probability integral
transform reduces the problem to uniform observations. If $X_i=x$ on this
scale, the conditional cost of stopping is
$1+\#\{k<i:X_k<x\}+(n-i)x$. Thus the earlier scores enter through their
entire counting function as $x$ varies.

Chow, Moriguti, Robbins and Samuels \cite{CMRS} studied the version
in which only the rank of each observation among those seen so far is
reported. Their limiting value is about $3.8695$. In June 1990, at a
meeting in Amherst, Robbins asked what happens when the observer sees
the scores themselves \cite{BF}. The change of information matters
twice. The current score predicts how many future draws will beat it.
The rejected scores determine the cost of accepting any future draw.
The example above separates these two effects.

Bruss and Ferguson \cite{BF} proved that the finite values increase and
are bounded by $7/3$. Their simple upper comparison uses a threshold
that depends only on time. Assaf and Samuel-Cahn \cite{AS} obtained
$V>1.85$ and bounded the limiting optimum among such memoryless rules
between $2.295$ and $2.327$. It remained possible, as Bruss \cite{B} explains, that remembering
scores would give a gain tending to zero. In the planar Poisson
formulation, Gnedin \cite{G} proved that a strict gain persists. His
analysis also identifies the initial threshold as the unique crossing
of two conditional costs. Bruss and Swan \cite{BS} studied a related
continuous-time model with a penalty for failure to select.

Recent work has made the size of the gain more precise. Gnedin and
Carreira \cite{GC} give a quantitative comparison of the finite and
Poisson values. They charge rejected observations their exponential
void probabilities, compare with a hyperbolic rule and construct
strategies using a moving window of observations. Meng \cite{MW}
reports a tight enclosure near $2.32659907658$ for the memoryless
value and shows how much can be gained by retaining just the running
minimum. A different question is the rate at which the finite values
approach $V$. We refer to sinana \cite{Z} and Meng \cite{MF} for
work on the finite-sample correction. Our finite comparison below
concerns the first decision.

\subsection{Origin of the question}
I heard Alexander Gnedin speak about his recent preprint with Marcos Costa
Santos Carreira \cite{GC} at the International Conference on
\emph{Stochastic Analysis, Statistics of Random Processes and Optimization},
held in Tbilisi and Bakuriani, Georgia, on 13--20 December 2026 \cite{meeting}.
I was presenting my work on stochastic transport calculus
\cite{STC} at the same meeting. His talk led me to ask which
coordinates would make the effect of a rejection easiest to measure.
Two questions arose. How much does one extra rejected score cost?
How does that cost change when we move the score?

\subsection{The Poisson problem and the main result}
Let the observations form a Poisson point process of unit intensity
on $(0,1)\times\R_+$, with coordinates arrival time and height.
Let $(\mathcal F_t)$ be the usual augmentation of its natural
filtration. Write $\mathcal T$ for the class of $(\mathcal F_t)$-stopping
times $\tau<1$ that select an atom $(\tau,Y_\tau)$ almost surely.
Let $R_\tau$ be its final rank among all arrivals in the strip.
A locally finite counting measure $A$ represents earlier observations
which can no longer be chosen. We count repetitions in $p\in A$. Put
\[
 N_A(y)=A([0,y)),\quad
 J(A)=\inf_{\tau\in\mathcal T}\E[R_\tau+N_A(Y_\tau)],\quad
 j(x)=J(\delta_x).
\]
We abbreviate $R_\tau,Y_\tau$ to $R,Y$ when the rule is clear.
The Poisson limit theorem \cite{G,GC} identifies $J(\emp)$ with $V$.
For infinite $A$ we assume $N_A(u)=O(1+u)$, as holds
almost surely for the histories considered here.

With no previous observation and one unit of time remaining,
an offer of height $x$ costs $1+x$ on acceptance and $j(x)$ on
rejection. Thus the initial acceptance threshold $b$ is determined by
\begin{equation}\label{root}
                 j(b)=1+b .
\end{equation}
This is the rank-loss case of Gnedin's threshold equation
\cite[Lemma~9(ii), preprint version]{G}. See also
\cite[Sec.~3.1]{GC}. For a fixed rule, moving the old point from $x$
to $x+d$, $d>0$, can improve the rank only if the process meets the
intervening strip. Thus $0\le j(x)-j(x+d)\le1-e^{-d}$.
Since $j(0)=V+1$, the continuous function $j(x)-1-x$ crosses zero
exactly once. Here and below, \emph{first threshold} refers to the empty history at time
zero. The infinite strip has no chronologically first arrival.

\begin{thm}[Computer-assisted bounds]\label{main}
The initial acceptance threshold and the limiting minimum expected rank satisfy
\begin{align*}
1.682934045841&< b <1.687790904771,\\
2.303310003551&< V <2.307044521245114 .
\end{align*}
\end{thm}

\paragraph{Numerical verification.}
The programs, input tables and execution records for Theorem~\ref{main}
are in the \href{https://github.com/colena/robbins-boundary/tree/main/Robbins_Joint}{\texttt{Robbins\_Joint}}
directory of the GitHub repository~\cite{repository} at\newline
\url{https://github.com/colena/robbins-boundary}.
The \href{https://github.com/colena/robbins-boundary/blob/main/Robbins_Joint/Robbins_Numerical_Supplement.pdf}{numerical supplement}
is part of the proof. The same directory contains the instructions
for assembling and checking the full verification archive.

\subsection{Contribution and comparison with other bounds}
Two observables describe the effect of moving a rejected height.
The first is the rank eventually selected, weighted by the time of
selection. Theorem~\ref{translation} gives the same identity at
every finite history $A$. If $\theta_h A$ shifts each old height
up by $h$ and $C_A=R+N_A(Y)$, then
\[
 -\left.\frac{\mathrm d}{\mathrm dh}J(\theta_h A)\right|_{h=0+}
 =\E_A^*[\tau C_A]-1
\]
under optimal play. In particular $\E_\emp^*[\tau R]=1$.
For a single mark, $q=-j'$ has mass one. The empty-history
balance in Corollary~\ref{recovery} gives
\[
 \frac{b^2}{2}=\int_b^\infty yq(y)\dd y,\qquad
 V=1+b-\int_b^\infty q(y)\dd y .
\]
Thus the same function determines both constants.

The second observable is the part of a unit change in rank that
survives the stopping decision at a given offer.
Proposition~\ref{derivative} expresses $q$ as its integral over
time. This local representation is useful for bounds. It lets
us separate a correction that can be averaged without conditioning
on continued play and retain the nearest higher rejected score.
Neither representation yet gives an equation for computing $q$
independently of the continuation problem.

To locate $b$ we combine local bounds on $q$ with estimates of
$j$ at two nearby heights. To bound $V$ from below we estimate
the losses of feasible rules after several rejections, using the
value $j$ for a single rejected observation and the cost of successive insertions. A lower
bound on $V$ in turn improves the lower bound for $j$.

For the upper bound on $V$ we construct a stopping rule that
retains a lower endpoint of the interval containing a rejected
observation. This information changes the within-bin comparison
rank used to decide whether to stop. The final rank is always
computed from the actual heights. A conditional transport lemma
allows us to repeat the comparison after further rejections.
An estimate of the gain from continuation guides the decisions.
We bound the expected rank of the resulting rule by integrating
over the actions actually taken. Section~\ref{new-policy} gives
the construction. The proof uses no external numerical bound on
$b$, $V$ or a continuation value.

We also obtain a finite-sample consequence. If $t_{m+1}$ is the
first threshold for $m+1$ uniform observations, then
$b-mt_{m+1}\ge0$ and
$\liminf_{m\to\infty}m(b-mt_{m+1})>1.18761$
(Theorem~\ref{finite-thm}).

For the initial threshold, the comparison of \cite[Remark~4.4]{GC}
with the hyperbolic rule of parameter $9/5$ gives $b\le657/380$.
A closer comparison is the interval $1.678<b<1.693$ reported
in \cite[p.~417, (403)]{Z}. The width in Theorem~\ref{main} is
$0.004856858930$, a reduction of $67.62\%$.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Deterministic bounds for $V$ & Lower endpoint & Upper endpoint\\
\midrule
Gnedin and Carreira \cite{GC} & 2.2202 & 2.313633\\
Meng \cite{MD} & 2.232273109559 & 2.312735039085\\
sinana, version 1.2 \cite{Z} & 2.303101262773 & 2.307162131036\\
Theorem~\ref{main} & 2.303310003551 & 2.307044521245114\\
\bottomrule
\end{tabular}
\end{center}
The first three rows are rounded outwards where necessary.
Our interval lies strictly inside the one obtained from
\cite[Theorem~68, p.~504, (455)]{Z}. Its lower endpoint is
higher by about $0.000209$ and its upper endpoint lower by about
$0.000118$. The width is $0.003734517694114$, about $8.04\%$
smaller. These bounds leave open which of the two rules has the smaller expected rank.

Among the deterministic computer-assisted bounds we found up to
26 December 2026, those in Theorem~\ref{main} give the narrowest
intervals for both $b$ and $V$. The digits displayed specify the
endpoints. For instance, the midpoint estimates have errors bounded by
\begin{align*}
 |b-1.685362475306|&<0.002428429465,\\
 |V-2.305177262398057|&<0.001867258847057 .
\end{align*}
Simulation studies locate $V$ more precisely under sampling
assumptions. In particular, sinana \cite[p.~64, (86)]{Z} reports
$[2.3065087435,2.3065098664]$ with joint coverage of at least
$99\%$ in the ideal experiment. Meng \cite{MS} reports
$[2.305939,2.306646]$ with coverage of at least $99.98\%$ for
the fixed design under the stated assumptions.

\subsection{The role of stochastic transport calculus}
At an offer $x$ with past $A$ and unit time remaining, stopping
costs $1+x+N_A(x)$. Continuing costs $J(A+\delta_x)$. Only the
first cost is determined by the number of earlier scores below $x$.
What information about $A$ should we keep for the second?

Stochastic transport calculus \cite{STC} suggests starting with
the operation on histories and asking how it acts on observables
in other coordinates. Four changes of coordinates are especially useful.

\paragraph{Translation.}
Shift all the heights together. Ranks between the shifted points
are unchanged. The effect of filling the vacant strip with new
Poisson arrivals is an operator on functions of selection time
and rank. On the rank itself its derivative at zero is $1-\tau C$.
The inverse operator gives the reverse optimality comparison in
Theorem~\ref{translation}. This is why the time of selection
appears in a derivative with respect to height.

\paragraph{Insertion.}
In the ordered list an extra rejection adds a point. In spacing
coordinates it splits a gap. In the family of Poisson averages
its increment becomes differentiation in intensity.
Section~\ref{stc} gives both representations. We use the first
gap to estimate $q$ in Section~\ref{moving} and the intensity
derivative to control quadrature in Section~\ref{crossing}.

\paragraph{Updating information.}
A rule may remember only whether a bin has been visited. Its
expected rank still depends on how many observations in that bin can
beat the chosen one. In generating function coordinates the
values and first derivatives at one propagate together.
Proposition~\ref{adaptive} uses this fact to evaluate the adaptive
continuations in the lower bound for $b$.

\paragraph{Conditioning on rejection.}
We use stochastic transport calculus to express both the rank
comparison and the conditional law after rejection in uniform
coordinates. A uniform coordinate in a bin may represent a score known to
lie above an earlier cutoff. The coordinate and the score need
not have the same order relative to the next offer. We retain
a lower endpoint of the possible interval and carry the rank
test through this change of coordinates. On rejection the
conditional density on the ordered simplex is nondecreasing in each coordinate.
Lemma~\ref{simplex-transport} restores uniform order statistics
while keeping the comparison positions below the true ones.
This is the transport used in the upper bound for $V$.

\paragraph{The cost of one more rejection.}
A rejected height $p$ adds one to the final rank whenever the fresh
strip below $p$ is empty. Following Gnedin and Carreira~\cite{GC},
we subtract this unavoidable cost and write
\[
 F(A)=J(A)-\sum_{u\in A}e^{-u},\qquad
 F(A+\delta_p)-F(A)=J(A+\delta_p)-J(A)-e^{-p}\ge0 .
\]
The increments of $F$ add by telescoping, even if the optimal rule
changes at every insertion. We may therefore keep a positive lower
estimate for any increment we can control and use zero for the rest.
Sections~\ref{insertion} and~\ref{sec:below} estimate the losses at
offers above $p$ and at the first offer below $p$.
Theorem~\ref{extra} shows why we may add them.

\paragraph{Moving a rejected score.}
Here the variable is the height of a point already present.
Move it from $x$ to $x+h$ on the same Poisson realisation. As in
the opening example, only offers in the intervening strip change
their immediate rank. At the first such offer, let $a$ be the
limiting smaller stopping cost and $w$ the common limit of the
continuation costs as $h\downarrow0$. The difference in optimal
costs there tends to
\[
 \min(a+1,w)-\min(a,w)=\min\{1,(w-a)_+\}.
\]
The change disappears if we continue in both cases and survives
in full if we stop in both. When the decision switches, only $w-a$
remains. Proposition~\ref{derivative} shows that disagreements outside
the strip contribute only $O(h^2)$ in expectation. This coupling
gives the derivative with respect to height. To bound it we retain
the nearest earlier point above $x$. At time $t>0$, conditional only
on the absence of earlier arrivals below $x$, the distance to this
point is exponential of rate $t$. Conditioning also on continued
play could bias that law. Starting from $V\ge2.30$, this argument
gives $q(x)>0.2404$ for $1\le x\le1.6916$ (Theorem~\ref{slope}).

\paragraph{What is lost by averaging?}
Return to the opening example and give the two histories equal
weight. Waiting costs $1.7$ or $1.5$, with mean $1.6$. If waiting
instead cost $1.6$ in both histories, its mean would be the same.
Yet the expected minimum of stopping and waiting is $1.55$ in the
first case and $1.6$ in the second. Thus the minimum cannot be
recovered from these means alone, an example of the criterion in
\cite[Sec.~5.2]{STC}.

An invertible change of coordinates preserves information. Choosing
to retain only a statistic in those coordinates is a further step.
For instance, let $G_i$ be the saving from continuation rule $i$
and $\mathcal G$ record counts in selected intervals. For finitely
many rules,
\[
 \max_i\E G_i
 \ \le\ \E\!\left[\max_i\E(G_i\mid\mathcal G)\right]
 \ \le\ \E\!\left[\max_i G_i\right].
\]
The middle term lets us choose a rule after observing the counts.
Section~\ref{sec:dense} uses this lower bound on the saving from
switching rules. Section~\ref{sec:accept} uses concavity to bound
the loss of accepting too early from above, retaining a weighted
sum of gaps. Both comparisons raise the lower bound for $V$.

Section~\ref{inputs} assembles the numerical proof, including the
Poisson derivative estimate used to locate $b$ and the direct
evaluation of the interval rule in Section~\ref{new-policy}.
Section~\ref{finite} returns to the finite problem.
Appendix~\ref{tail} treats the two unbounded integrations.
The numerical supplement gives the quadrature errors and the
arithmetic of the comparisons.

\clearpage{\small\setlength{\baselineskip}{12.25pt}\tableofcontents}
\clearpage
\section{Bellman comparison and stochastic transport}\label{comparison}
At each arrival we compare the cost of stopping with that of
continuing optimally. We first show how the losses from individual
decisions add up. We then express insertion and translation in coordinates
adapted to each operation. Translation gives a common derivative
formula for finite histories and leads to the recovery of $b$ and $V$.

\subsection{Stopping and continuation costs at an arrival}
Let $\xi_t$ be the height measure of the new arrivals through time
$t$. Dilation of a counting measure moves each atom and preserves its
mass. For $r=1-t>0$, define
\[
 \mathcal D_r A=\sum_{p\in A}\delta_{rp},\qquad
 H=\mathcal D_r(A+\xi_{t-}),\qquad x=ry ,
\]
where $y$ is the observed height. In these coordinates the future
process has unit intensity and unit duration. The conditional
expected rank on stopping and the optimal continuation cost are
respectively
\[
 S(H,x)=1+x+N_H(x),\qquad J(H+\delta_x).
\]
At a fixed history we abbreviate these costs to $S$ and $J_x$.
The advantage of stopping over continuing optimally is
$\Delta_*(H,x)=J_x-S$. A positive sign favours stopping.

\begin{lem}[A countable family suffices]\label{lem:measure}
The infimum defining $J$ can be taken over a single countable family
of rules for all initial histories of at most linear growth. In
particular there are measurable $\epsilon$-optimal continuations.
\end{lem}
\begin{proof}
For each fixed initial history a rule is a rule on the fresh process.
A selected height $Y$ has a density $f$ since the process has no point
in any prescribed height set of Lebesgue measure zero. A finite
expected fresh rank $C$ implies $\E Y<\infty$. Indeed, pathwise
$\xi_1([0,y))\ge y/2-Z$ for all $y$, where $\E Z<\infty$.
To see this take the supremum of
$((n+1)/2-\xi_1([0,n)))_+$ over integers $n\ge0$ and use
$\E\exp(n/2-\xi_1([0,n)))=\exp(n(e^{-1}-1/2))$.
The attainable pairs $(C,f)$ form a subset of the separable space
$\R\times L^1((1+y)\,dy)$. Choose a countable dense subset of these
pairs and one realising rule for each. For every $A$ as in the lemma,
\[
 (C,f)\longmapsto C+\int_0^\infty A([0,y))f(y)\,dy
\]
is continuous. Its infimum is unchanged. Each member is measurable
in $A$, so the first index within $\epsilon$ works. Independent
auxiliary randomisation cannot lower the infimum.
\end{proof}

If a rule $\pi$ with expected cost $C^\pi(A)$ selects at $\tau$, then
\begin{equation}\label{regret}
 C^\pi(A)-J(A)\ \ge\
 \E_A^\pi\left[\sum_{t<\tau}(J_x-S)_++(S_\tau-J_{x_\tau})_+\right].
\end{equation}
Here $\E_A^\pi$ denotes expectation when the rule $\pi$ is followed
from history $A$. The sum runs over actual rejections, with $x$ and $H$ evaluated
anew at each arrival. The last term is the loss on acceptance.

To prove \eqref{regret}, enumerate the arrivals in a bounded
rectangle. Compare following $\pi$ until the $k$th such arrival
and then switching to optimal play with postponing the switch to
the next arrival. If the $k$th arrival is reached, both rules have
the same past. Postponement costs at least the loss from the action
prescribed by $\pi$ there. If no switch occurs, retain $\pi$.
Telescoping gives the inequality for the rectangle. We may use
continuations within summable errors of the infimum and then send
their sum to zero. Exhausting the strip gives \eqref{regret} by
monotone convergence.

The reference rule selects the first offer with $x<2$. Its expected cost and the tail probability of its selected height are
\[
 P(H)=7/3+\sum_{p\in H}K(p),\qquad
 K(p)=\begin{cases}1-p/3,&p\le2,\\4/(3p^2),&p>2.\end{cases}
\]
Indeed the remaining fraction at selection has density $2r$, independently of the scaled height, uniform on $[0,2]$. The conditional mean fresh rank is $1+x+\int_r^1(x/r-2/u)_+\,du$. Integration gives $7/3$. Integrating the probability that $x/r>p$ gives $K(p)$.
\subsection{Localisation and the optimal selector}
The rule that accepts when $S\le J_x$ will be used in differentiating
the value. We give the localisation argument because the total arrival
rate in the strip is infinite.

\begin{lem}\label{loc}
The rule that stops when $S\le J_x$ attains $J(A)$. For a deterministic rule with a
bounded scaled acceptance threshold on $[0,T]$, $T<1$, the expected decision losses
in \eqref{regret} through $T$ equal its excess cost when paths still active at $T$
incur the optimal continuation cost there.
\end{lem}
\begin{proof}
Put $r_T=1-T$ and $M_T=1+P(\mathcal D_{r_T}(A+\xi_T))$. Since $K$ decreases,
$M_T$ dominates the reference cost at any earlier time, including
one additional insertion. It has finite second moment by
$\int K^2\le\int K=2$. Use the optimal continuation cost at $T$ on survival.
Allow decisions only at heights up to $L\ge 2/r_T$, retaining all
arrivals in the history. Condition at each visible arrival and
telescope the excess of the chosen cost over the minimum.
The Poisson tail justifies truncation in the number of decisions.

Restricted continuation costs decrease to the unrestricted ones.
Indeed an admissible rule that attempts to select above $L$ can switch
there to the reference rule. For each fixed rule the probability of replacement
tends to zero and its extra expected cost is bounded by the expectation
of $M_T$ on that event. Take near minimisers and apply the same argument
after each fixed insertion. Lemma~\ref{lem:measure} supplies the measurable
continuations in these comparisons.

For each proposed $y$, the rejection loss while active depends only
on the past. Compensate this predictable integrand first. Then bound
the restricted continuation cost by $M_T$ on the background path.
The loss vanishes for $ry>M_T$ and integrates in $y$ to at most
$M_T^2/r_T$. The deterministic rule accepts at
bounded scaled heights with integrable earlier counts.
Dominated convergence proves the asserted identity. For the selector,
imitate it until any proposed acceptance above $L$, then switch to
the reference rule. Before the switch, any permitted acceptance is optimal
also in the restricted problem, and the rejection losses tend to zero
by the same majorant. The replacement costs at most
$\E[M_T\ind_{\{M_T\ge r_TL\}}]$ in expectation. All proposals of the selector through $T$ lie below $M_T/r_T$, so a first proposal exists whenever there is one.
We obtain
\[
 J(A)=\E\left[S_\tau\ind_{\{\tau\le T\}}+
        J(\mathcal D_{r_T}(A+\xi_T))\ind_{\{\tau>T\}}\right].
\]
On perpetual survival the last cost tends to infinity almost
surely. A void below $r_T^{-1/2}$ in the remaining strip gives the
lower estimate $e^{-\sqrt{r_T}}N_{\xi_T}(r_T^{-1/2})$.
Fatou's lemma rules out this event. Monotone convergence for the
first term and the definition of the infimum give optimality.
\end{proof}

\subsection{A signed identity for the lower bound}
Start from a prescribed history $A$. A deterministic comparison rule
accepts when $x<B(v)$, where $v=(1-t)^{-1}$. Its survival probability
and the intensity of the scaled fresh past on survival are
\begin{equation}\label{survival}
 s(v)=\exp\left\{-\int_1^v B(w)\frac{\dd w}{w}\right\},\qquad
 \rho_v(p)=\int_1^v\frac v{w^2}\ind_{\{vp>wB(w)\}}\dd w .
\end{equation}
Indeed the past that remains after deleting the acceptance region
is an independent Poisson process. Take the scaled thresholds $1.74,1.78,1.82,1.84,1.86$
on the intervals with endpoints $1,9/8,5/4,3/2,2,128$, and then the
thresholds of Appendix~\ref{tail}. Throughout, $1<\inf B\le B\le2$.
The advantage of stopping over rejecting $x$ and then following
the reference rule is
\[
 \Delta_{\rm ref}(H,x)=P(H+\delta_x)-S(H,x).
\]
It exceeds $\Delta_*(H,x)$ by the nonnegative gain
$P(H+\delta_x)-J(H+\delta_x)$ from continuing optimally.

\begin{prop}\label{signedprop}
For a measurable threshold function $B$ with $1<\inf B\le B\le2$, with expectations at fixed $v$ taken
over the sum of $\mathcal D_{1/v}A$ and a Poisson cloud of intensity $\rho_v$,
\begin{align}
 P(A)-J(A)={}&\int_1^\infty\frac{s(v)}v
 \left[\int_0^{B(v)}\E (S-J_x)_+\dd x\right.\notag\\
 &\left.\qquad+\int_{B(v)}^\infty \E\{(J_x-S)_+
 -\ind_{\{x<2\}}\Delta_{\rm ref}(H,x)\}\dd x\right]\dd v .
 \label{payment}
\end{align}
\end{prop}
\begin{proof}
Apply Lemma~\ref{loc} up to $T$. Compare the same decisions with
those of the reference rule, charging the reference continuation at $T$ in
this second calculation. The only change in action occurs on
$B(v)\le x<2$, where the signed difference is $\Delta_{\rm ref}(H,x)$. Subtract the
two identities and use the Poisson compensation formula with
$\dd t\,\dd y=\dd v\,\dd x/v$. Both expected terminal costs are
bounded by $s(v)(P(\mathcal D_{1/v}A)+2(v-1))$, which tends to zero since $P(\mathcal D_{1/v}A)=O_A(v)$ by partial summation. The comparison
has finite mean cost by the same bound on the mean number of past
competitors and $\inf B>1$. The signed part is absolutely integrable
since $\E|\Delta_{\rm ref}(H,x)|=O(v)$ for $x\le2$.
\end{proof}

In \eqref{regret}, an estimate from below for the loss of an actual
rejection reduces an upper bound on $V$. In \eqref{payment}, an
estimate from above for each integral raises a lower bound on $V$.
This reversal is why equality for the comparison rule matters.

\subsection{One insertion in two coordinate systems}\label{stc}
Write $I_p f(A)=f(A+\delta_p)$ and $D_p=I_p-1$.
If $\mathcal P$ is an invertible averaging map on observables,
an operation $L$ on their means acts on the observables as
$\mathcal P^{-1}L\mathcal P$ \cite[Definition~2.1]{STC}.
We give two representations of $D_p$. In the first we vary the
intensity of an extra count. In the second we express the entire
configuration by its spacings.

\paragraph{Poisson intensity coordinates.}
Let $N_1,\ldots,N_d$ be independent Poisson counts with means
$u_1,\ldots,u_d$. Allow the means to vary independently, even if
later we evaluate them along a single curve. For functions of
$n\in\mathbb N_0^d$ satisfying $|f(n)|\le C R^{|n|}$ for some
$C>0$ and $R\ge1$, put
\[
 (\mathcal P f)(u)=\E_u f(N)
 =e^{-\sum_i u_i}\sum_n f(n)\frac{u^n}{n!},\qquad
 (\mathcal P^{-1}g)(n)=n!\,[u^n]\left(e^{\sum_i u_i}g(u)\right).
\]
Here $|n|=\sum_i n_i$, $n!=\prod_i n_i!$ and $u^n=\prod_i u_i^{n_i}$.
The series converges locally uniformly for complex $u$, so the
coefficient formula recovers $f$ from its averages. The image is
an algebra. Indeed, for $g=(\mathcal P f_1)(\mathcal P f_2)$ the
multinomial formula bounds the inverse coefficients by
$C_1 C_2(1+R_1+R_2)^{|n|}$. This gives the transported product
$f_1\diamond f_2=\mathcal P^{-1}g$ on the same space.

Write $\Delta_i f(n)=f(n+e_i)-f(n)$ for insertion into count $i$.
Differentiating the series and shifting its index give
\begin{equation}\label{intensity}
 \partial_i\mathcal P f=\mathcal P\Delta_i f,\qquad
 \mathcal P(n_i f)=u_i(1+\partial_i)\mathcal P f .
\end{equation}
These are the Poisson identities of \cite[(2.8) and Sec.~6.4]{STC},
here also valid for indicators. For instance,
$n_i\diamond n_j=n_i(n_j-\delta_{ij})$, whereas the ordinary
product $n_i n_j$ includes the diagonal contribution $n_i$ when $i=j$.
This difference enters the conditional variance in
Section~\ref{two-decisions}.

Now let $f$ act on histories. For a fixed past $A$ put
$f_{A,p}(n)=f(A+n\delta_p)$. The first identity in \eqref{intensity},
in one variable at zero, reads
\[
 D_p f(A)=\left.\frac{\mathrm d}{\mathrm d u}\E f(A+N_u\delta_p)\right|_{u=0+},
 \qquad N_u\sim\Pois(u),
\]
provided $f_{A,p}$ satisfies the growth bound. We apply it to the
cost of rejection in Section~\ref{insertion}.

\paragraph{Spacing coordinates.}
For the part of a history above $B$, write $y_{-1}=B$ and
$B<y_0\le y_1\le\cdots$ with $y_i\to\infty$. Fix $\lambda>0$ and put
\[
 E_i=\lambda(y_i-y_{i-1}),\qquad
 y_i=\Phi_\lambda(E)_i=B+\lambda^{-1}\sum_{j=0}^i E_j .
\]
The inverse takes successive differences. We allow $E_i=0$ for
$i\ge1$ to represent repetitions, require $E_0>0$ and take
$\sum_i E_i=\infty$. For a homogeneous
Poisson process of rate $\lambda$, the $E_i$ are independent standard
exponentials. The averaging map $\mathcal U f(E)=f(\Phi_\lambda(E))$
is the deterministic case of \cite[Definition~2.1]{STC}, with
point masses as averaging laws. On measurable functions defined
pointwise, the map and its inverse preserve the ordinary product.

For $y_{i-1}<p\le y_i$, let $\mathcal S_p$ replace $E_i$ by the pair
$\lambda(p-y_{i-1}),\lambda(y_i-p)$, leaving the other gaps in
order. Then
\begin{equation}\label{split}
 (\mathcal U D_p f)(E)=(\mathcal U f)(\mathcal S_p E)-(\mathcal U f)(E).
\end{equation}
Indeed the partial sums now give the old list with $p$ inserted.
We work pointwise since insertion at a fixed height can give a
singular law. For a fixed gap sequence $E$ the left side of
\eqref{split} is precisely the intensity derivative above at
$A=\Phi_\lambda(E)$ whenever the growth condition holds. Thus the
two representations describe the same difference. With a Poisson
past, the spacing representation lets us keep the first gap and
average over all the rest independently.

\subsection{Translating the whole history}\label{sec:translation}
There is a change of coordinates which acts at every finite level
of the Bellman problem. Move all old heights by the same amount.
Their spacings stay fixed. If we translate the fresh process with
them, the only change in the experiment is a new strip along the
bottom. Its effect on the cost can be computed before optimising.

Write $\theta_h A=\sum_{i=1}^m\delta_{a_i+h}$ for
$A=\sum_{i=1}^m\delta_{a_i}$, and let $C_A=R+N_A(Y)$ be the realised
rank, including the old points. Write $\E_A^*$ and $\PP_A^*$ for expectation and probability
under the optimal rule of Lemma~\ref{loc}. Put
\[
 Q(A)=\E_A^*[\tau C_A]-1,\qquad c_m=7/3+m .
\]
In particular $J(A)\le c_m$ by comparison with the reference rule.

\begin{thm}[Global translation identity]\label{translation}
For every finite history, allowing ties and points at zero,
\begin{equation}\label{translate}
 -\frac{\mathrm d}{\mathrm dh}J(\theta_h A)=Q(\theta_h A),
 \qquad 0\le Q(\theta_h A)\le m,\qquad h\ge0 .
\end{equation}
At zero the derivative is taken from the right. For two lists of the
same length, paired in any order,
\begin{equation}\label{Qlip}
 |Q(A)-Q(B)|\le \frac{c_m+2}{2}\sum_{i=1}^m |a_i-b_i| .
\end{equation}
Consequently
\begin{equation}\label{time-rank}
 \E_\emp^*[\tau R]=1,\qquad
 q(x):=-j'(x)=\E_{\delta_x}^*[\tau C_{\delta_x}]-1,\qquad
 q(0)=\E_\emp^*\tau .
\end{equation}
In particular $0\le q\le1$ and $q$ is $8/3$-Lipschitz.
\end{thm}

\begin{proof}
\emph{Transport of a fixed rule.}
Shift the old list and fresh process upwards by $h>0$ and fill
the strip of height $h$ with an independent unit Poisson process.
Follow the given rule in the upper strip, taking the first lower
arrival if it comes earlier. Given the entire upper path, write
$(t,c)$ for the selection time and realised rank of the original
rule. On functions $f(t,c)=a(t)c+d(t)$ with bounded measurable
coefficients the conditional expectation of the new observable is
\begin{align*}
 (\mathcal T_h f)(t,c)
 &=e^{-ht}f(t,c+h(1-t))\\
 &\quad+\int_0^t h e^{-hu}f\big(u,1+\tfrac h2(1-u)\big)\dd u .
\end{align*}
Indeed, an upper selection is beaten by all later lower points.
The first lower arrival has uniform height in the new strip, with
no earlier point below it. Affinity permits us to insert the
conditional mean rank in each branch.

Two successive independent strips give
$\mathcal T_h\mathcal T_k=\mathcal T_{h+k}$ for $h,k\ge0$.
The formula preserves affinity and is entire in the strip width
for each $(t,c)$. Thus, for fixed $h>0$, continuation in $k$ gives
$\mathcal T_h\mathcal T_{-h}f=f$. Negative widths here refer to the
inverse operator. For the rank observable $\mathsf c(t,c)=c$ we get
\begin{equation}\label{transport-rank}
 (\mathcal T_h\mathsf c)(t,c)
 =e^{-ht}c+h-\frac{h^2}{2}\int_0^t e^{-hu}(1-u)\dd u
 =c+h(1-tc)+O\big(h^2(1+c)\big).
\end{equation}
The error bound is uniform for $0\le t\le1$ and $|h|\le1/2$.

\smallskip
\emph{Comparison in both directions.}
Taking the upper rule optimal at $A$ bounds $J(\theta_h A)$
from above. Conversely, for $0<h\le1/2$ the optimiser at
$\theta_h A$ must accept the first lower arrival if reached.
Stopping costs at most $1+h$. Rejection costs at least $1+e^{-h}$
by the void probability for that offer. Run this optimiser with
an empty lower strip and shift the upper path down. This defines
a rule of finite mean cost at $A$, since the empty-strip event is
independent of the upper path and has positive probability.
By adaptedness, adding back the lower strip transports this rule
exactly to the optimiser at $\theta_h A$. Applying the inverse
to the rank observable therefore gives
\[
 J(A)\le \E_{\theta_h A}^*
 [(\mathcal T_{-h}\mathsf c)(\tau,C_{\theta_h A})].
\]
The two comparisons and \eqref{transport-rank} yield
\begin{equation}\label{translation-envelope}
 -hQ(\theta_h A)-O_m(h^2)\le J(\theta_h A)-J(A)
 \le -hQ(A)+O_m(h^2).
\end{equation}

\smallskip
\emph{Stability under a change of decisions.}
We prove \eqref{Qlip}. First take $a_i\le b_i$ and
$D=\sum_i(b_i-a_i)<1$. Use the same fresh stream up to the earlier
selection. At a reached offer $(t,y)$ denote the stopping and continuation
costs by $S_A,L_A$ and $S_B,L_B$, with $r=1-t$. Then
\[
 k(y)=S_A-S_B=N_A(y)-N_B(y)\ge0,\qquad
 \int_0^\infty k(y)\dd y=D,\qquad 0\le L_A-L_B\le rD .
\]
The last estimate follows by imitating a rule and counting fresh
points in the scaled intervals swept by the old marks.

At the earlier selection let $\Delta$ be the conditional difference
of the two final time-weighted ranks, in the order $A$ minus $B$.
A continuation of cost $L$ has conditional time-weighted cost
between $tL$ and $L$. On $k>0$ only $B$ can accept alone, since
$k\ge1>rD$. If it does, $S_B\le L_B\le L_A\le S_A$.
Thus $0\le\Delta\le tk+rL_A$, also valid for common acceptance.
On $k=0$ common acceptance contributes zero. Only $A$ can accept
alone, in which case $0\le S_B-L_B\le rD$ and
$-rL_B\le\Delta\le trD$. Such offers occupy length at most $D$,
since $S_B-L_B$ increases at rate at least $r$ in the sense of
increments.

Write $H_A=\mathcal D_r(A+\xi_{t-})$. We have $L_A\le J(H_A)+1$ and
$\E[\ind_{\{\tau_A\ge t\}}J(H_A)]\le J(A)$ by conditional optimality,
and likewise for $B$. Compensate the preceding bounds up to the
earlier selection, using $|\{k>0\}|\le D$. This gives
\[
 -\frac{J(B)+1}{2}D\le Q(A)-Q(B)
 \le \frac{J(A)+2}{2}D+\frac{D^2}{6}.
\]
Indeed the term in $tk$ integrates to $D/2$ and that in $trD$
to at most $D^2/6$. Subdivide the displacement into equal steps
and use $J\le c_m$ throughout. Telescoping and passing to the
limit removes the quadratic term and the restriction on $D$.
For moves of either sign pass through the coordinatewise maximum.
The two distances add to the original distance.

Now \eqref{translation-envelope} gives \eqref{translate} from the
right and, by starting one step earlier, from the left. Monotonicity
and the swept intervals bound the derivative. The empty list is
fixed by every translation. A mark at zero adds one to every rank
and leaves the optimal decisions unchanged. These observations and
the singleton case give \eqref{time-rank}.
\end{proof}

\subsection{Recovering the threshold and the value}\label{sec:recovery}
Integration of $-j'$ would usually leave an unknown constant.
The empty history supplies the missing condition, since the
problem has the same value after rescaling any remaining time
interval with no past.

\begin{cor}[Recovery from sensitivity to a single rejection]\label{recovery}
The function $q$ is a probability density on $\R_+$ with finite
first moment, and
\begin{equation}\label{qtail}
 j(x)-V=\int_x^\infty q(y)\dd y .
\end{equation}
The initial threshold is the unique positive solution of the first
equation below. The second then gives the limiting value.
\begin{equation}\label{recover}
 \frac{b^2}{2}=\int_b^\infty yq(y)\dd y,\qquad
 V=1+b-\int_b^\infty q(y)\dd y .
\end{equation}
\end{cor}
\begin{proof}
Imitating the fresh optimiser gives
$0\le j(x)-V\le\PP_\emp^*(Y>x)$. This upper bound is integrable
by the height estimate in Lemma~\ref{lem:measure}. Thus
$j(\infty)=V$, giving \eqref{qtail} by Theorem~\ref{translation}.
Use $j(0)=V+1$ for the mass and Tonelli's theorem for the moment.

We next justify the empty-history balance
\begin{equation}\label{empty-balance}
 0=\int_0^b(1+y-V)\dd y+\int_b^\infty(j(y)-V)\dd y .
\end{equation}
Localise first to heights below $M>V+3$ during a time interval
of length $v$. Put $r=1-v$ and
$g_r(y)=\min\{1+ry,j(ry)\}$. With no low offer the conditional
cost is at least $V$. With just one, at height $y$, it is at least
$g_r(y)$. Indeed, one may drop all earlier high competitors.
A high selection before $v$ costs at least $1+rM$ in conditional
mean by the independent future, which dominates $V+1$ for small
$v$. On waiting to $v$ the low point, if present, becomes an old
mark at $ry$. The probability of two or more low offers is
$O_M(v^2)$.

For the reverse estimate ignore the high offers until $v$.
At the first low offer use the comparison defining $g_r$. If it
is rejected, wait to $v$ and play the optimal singleton rule
for $ry$, disregarding any further early points. With no low
offer play the fresh optimum from $v$. The expected charge for
further low points is $O_M(v^2)$. On paths with a low offer the
expected charge from early high offers is also $O_M(v^2)$ by
independence and the bound
$\sup_x\E_{\delta_x}^*Y\le 2(c_1+\E Z)$ from the proof of
Lemma~\ref{lem:measure}. With no low
offer this last charge is bounded by
\[
 \frac{v}{r}\int_{rM}^{\infty}\PP_\emp^*(Y>y)\dd y .
\]
The probabilities of zero and one low offer are $e^{-vM}$ and
$vMe^{-vM}$, with the single height uniform on $[0,M]$. Subtract
$V$, divide by $v$ and let $v\downarrow0$ in the two comparisons.
We obtain
\[
 -\int_M^\infty\PP_\emp^*(Y>y)\dd y
 \le \int_0^M(g_1(y)-V)\dd y \le 0 .
\]
Letting $M\uparrow\infty$ and using \eqref{root} proves
\eqref{empty-balance}.

Finally, $V=1+b-\int_b^\infty q$ by \eqref{root} and
\eqref{qtail}. In \eqref{empty-balance} the second integral
equals $\int_b^\infty(y-b)q(y)\dd y$. Substitution cancels
the two terms in $b\int_b^\infty q$ and gives \eqref{recover}.
The left side of the first equation increases strictly from zero.
Its right side decreases weakly from a positive finite value to zero.
\end{proof}

The density $q$ measures sensitivity to a single rejected
observation. The bound $j(x)-V\le\PP_\emp^*(Y>x)$ does not
identify $q$ with the density of the optimally selected height.

These formulas distinguish two questions. Knowledge of $q$ suffices
to recover both constants. Finding $q$ still involves the decisions
made after further rejections. Moreover, a uniform approximation
on a bounded interval alone gives no error bound for the first
moment in \eqref{recover}. For the numerical proof we instead
estimate $j$ at two heights and integrate $q$ only between them.

\section{Moving a single rejected observation}\label{moving}
Theorem~\ref{translation} expresses $q$ through the rank at the
time of selection. For bounds it is useful to see where that
sensitivity accumulates before selection. We now keep the fresh
process fixed and move only the rejected height $x$.

\subsection{The derivative as an integral of a clipped advantage}
Let $\tau_x$ denote the optimal selection time with old list
$\delta_x$, and put $\psi(u)=\min(1,u_+)$. Time and height in this
section are in physical units unless a factor $r=1-t$ is shown.
\begin{prop}\label{derivative}
For $x>0$ the sensitivity in \eqref{time-rank} satisfies
\begin{equation}\label{clipform}
 q(x)=\E\int_0^{\tau_x}
 \psi\big(J(\mathcal D_r\xi_{t-}+2\delta_{rx})-1-rx-N_{\xi_{t-}}(x)\big)\dd t .
\end{equation}
\end{prop}
\begin{proof}
Use the same fresh process for both old heights. Mimicking the same
rule on the two lists gives
\[
 0\le J(A+\delta_x)-J(A+\delta_{x+d})
 \le 1-e^{-d}\le d,\qquad d>0 .
\]
A change in rank for a fixed selection requires at least one point in the swept interval
$(x,x+d)$. Stop the coupling at the first such arrival, common
acceptance, or disagreement outside the interval. Outside the interval
the stopping costs coincide and the continuation costs differ by at most
$rd$. As the physical offer increases, its stopping cost minus its
continuation cost increases at rate at least $r$ in the sense of
increments. The disagreement set therefore has length at most $d$.
Its probability of being reached is at most $d$ by compensation.
At the first of these events, the strong Markov property and
Lemma~\ref{loc} identify each conditional cost with the minimum of its
two costs. At disagreement the two minima differ by at most
$d$, so this part costs at most $d^2$.

Common acceptances contribute zero. At a first swept arrival $y$ we
have $N_{\xi_{t-}}(y)=N_{\xi_{t-}}(x)$ and the two stopping costs
differ by one. Replacing $y$ and $x+d$ by $x$ in the continuation
costs changes each by at most $2rd$. With $a=1+rx+N_{\xi_{t-}}(x)$ and
$w=J(\mathcal D_r\xi_{t-}+2\delta_{rx})$, the difference at this arrival is
\[
 \min(a+1,w)-\min(a,w)+O(d)=\psi(w-a)+O(d).
\]
Compensating the first swept arrival contributes a factor $d$.
Replacing the common active time by $\tau_x$ costs another $O(d^2)$,
since a sweep or disagreement has probability at most $2d$.
Dividing by $d$ and using \eqref{time-rank} proves
\eqref{clipform}.
\end{proof}

\subsection{A sufficient condition for optimal acceptance}
Put $p_*=1.6916$ throughout the rest of this section. The test uses
only $V\ge2.30$ from Section~\ref{baseline} and requires no numerical estimate of $j$.

\begin{lem}\label{mandatory}
If $V\ge2.30$, then $j(p_*)+e^{-p_*}>1+p_*$. With one rejected observation
$x\le p_*$, the optimal rule accepts the first new arrival below
$x$ if it has not already stopped.
\end{lem}
\begin{proof}
Write $p=p_*$ and $m=9/4$. Run any rule for $\delta_p$ on the fresh
strip, remembering the prescribed mark in its decisions. Above
$V+e^{-p}$ its cost includes the losses of \eqref{regret} for the
fresh strip and the probability of selecting above $p$ when a fresh
point below $p$ exists.

Suppose the first arrival below $m$ occurs at $(t,y)$ with $p<y<m$,
of density $e^{-mt}\dd t\,\dd y$. A selection by then lies above $p$,
and a later point falls below $p$ with probability $1-e^{-rp}$.
If the rule continues, the loss is at least $(1.30-mr+e^{-mr})_+$
by the void probability for the rejected offer. Both bounds dominate
\[
 h(r)=\frac98\big[\min\{r,2(2/3-r)\}\big]_+ .
\]
Indeed $1-e^{-4p/9}>1/2$, so concavity up to $4/9$ and monotonicity
thereafter give the first comparison. For $r\le2/3$,
$e^{-mr}\ge e^{-3/2}>1/5$, giving the second. Integration yields
\begin{align*}
 j(p)-V-e^{-p}
 &\ge(m-p)\int_0^1e^{-m(1-r)}h(r)\dd r\\
 &=\frac{9(m-p)}{8m^2}
 \big(e^{-9/4}+2e^{-3/4}-3e^{-5/4}\big)>.0236535 .
\end{align*}
For $u\ge0$ the Taylor polynomials of $e^{-u}$ at zero of degrees
$15$ and $16$ give lower and upper bounds, respectively. They give the last inequality and
$e^{-p}>.1842245$. Hence
$j(p)+e^{-p}-1-p>1.30+2(.1842245)+.0236535-p=.0005025$.
On the first fresh arrival $y<x$
the immediate cost is $1+ry$. Rejection costs at least
$j(rx)+e^{-ry}\ge j(p)+e^{-p}$. This proves the claim.
\end{proof}

\subsection{A correction independent of the survival event}
Write $\Pi_t^x$ for a Poisson process of heights above $x$ of rate $t$.
The point of the next identity is that the second term uses this
ordinary Poisson law, even though the optimal rule depends on the past.

\begin{prop}\label{diagonal}
Under the hypothesis of Lemma~\ref{mandatory}, for $0<x\le p_*$,
\begin{equation}\label{diag}
 q(x)=\E\tau_x-
 \int_0^1e^{-xt}\E\big[2+rx-J(2\delta_{rx}+\mathcal D_r\Pi_t^x)\big]_+\dd t .
\end{equation}
\end{prop}
\begin{proof}
While the optimal rule is active there has been no fresh point below $x$.
The comparison in Lemma~\ref{mandatory} gives
$J(2\delta_{rx}+\mathcal D_r\xi_{t-})\ge j(rx)+e^{-rx}>1+rx$.
Hence the clip in \eqref{clipform} equals one minus the positive
part in \eqref{diag}. Consider a path with no point below $x$ up to
$t$ on which the selector has already stopped at $(u,y)$, $y>x$.
At that decision the continuation cost was at least $2+(1-u)y$.
The list in the diagonal value at time $t$ contains the rejected
alternative's list with all heights multiplied by $r/(1-u)$, and
possibly further marks. Moving marks down and inserting marks both
increase the cost weakly. Thus the diagonal value is at least
$2+(1-u)y>2+rx$ and the correction vanishes on this path. We may
integrate it over the whole event of no point below $x$, of
probability $e^{-xt}$. Independence of the two strips proves the formula.
\end{proof}

The first term in \eqref{diag} still uses the optimal stopping rule.
The second involves a value with two equal marks and a random history.
Consequently this identity alone does not give a closed equation for
$q$. It allows one to estimate the two terms separately.

\subsection{The nearest rejected observation}
Proposition~\ref{diagonal} lets us average the correction under
the ordinary Poisson law. We now use the first spacing coordinate
of Section~\ref{stc} to locate the nearest point above $x$.
Retaining this one coordinate gives a lower bound on $q$.
\begin{thm}\label{slope}
If $V\ge2.30$, then $q(x)>.2404$ for $1\le x\le p_*$.
\end{thm}
\begin{proof}
Lemma~\ref{mandatory} and compensation give
$\Pr(Y<x)=x\E\tau_x$ for the optimal choice with the old mark $x$.
Its fresh rank has expectation at least $V$. By \eqref{clipform},
\begin{equation}\label{lifetime}
 1+V-j(x)\le x\E\tau_x,\qquad
 q(x)\le \E\tau_x\le (1-e^{-x})/x.
\end{equation}

\paragraph{An upper bound on $j(p_*)$.}
With the old mark $p_*$, accept the first fresh point below $p_*$
until time $T=.27$ and switch then to the reference rule on survival.
Write $s=1-T$ and $a=sp_*$. The expected rank is
\[
 \frac{1+p_*}{2}+e^{-p_*T}
 \left[\frac73-\frac{1+a}{2}
        +\frac Ts(2-a+a^2/6)+1-a/3\right]<2.7274 .
\]
Before the switch the density is $p_*e^{-p_*t}$ and the conditional mean
rank is $1+(1-t)p_*/2$. At the switch the rejected cloud contributes
$(T/s)\int_a^\infty K(w)\dd w$ and the old point contributes $K(a)$.
The last bound in \eqref{lifetime} is below $.54$ for $x\ge1.4$.
Using the reference for the first interval gives $j(x)\le U(x)$, where
\[
 U(x)=\begin{cases}
 (10-x)/3,&1\le x\le1.4,\\
 2.7274+.54(p_*-x),&1.4<x\le p_* .
 \end{cases}
\]

\paragraph{Conditioning before survival.}
Assume $q\ge\beta$ on $[1,p_*]$, initially with $\beta=0$.
Write $z=xt$ and $w=x-z$. While the rule is active there is no
previous fresh point below $x$. For $w<1$ the clip in \eqref{clipform}
is one, because $V+2e^{-w}>2+w$. For $w\ge1$ we have
$j(w)\ge j(x)+\beta z$.
By Proposition~\ref{diagonal} the loss from replacing the clip by
one can be integrated over the event of no point below $x$ before
$t$. Its probability is $e^{-z}$.
Condition on this void alone. For $t>0$ take $B=x$ and $\lambda=t$
in the spacing map. The nearest earlier point above $x$ is
$M=x+E_0/t$, where $E_0$ is a standard exponential variable. Its void
charge at time $t$ is $e^{-rx}Z$, with
\[
 Z=e^{-r E_0/t},\qquad
 \E[Z\mid\text{void}]=\int_0^\infty e^{-(1+r/t)y}\dd y
       =\frac{t}{t+r}=t .
\]
The equality uses $r=1-t$. Conditioning also on optimal survival
could change this mean.

Keep one copy of the old mark in $j(w)$ and charge the other copy
and $M$ their void probabilities. With $c=e^{z-p_*}\le e^{-w}$ the
loss is bounded by $[2+x-j(x)-(1+\beta)z-c(1+Z)]_+$.
Put $R=[2+x-j(x)-(1+\beta)z-c]_+$. The chord of the convex function
$u\mapsto(R-cu)_+$ on $[0,1]$ gives the conditional upper bound
$R-t\min(R,c)$. We may decrease $t$ to $z/p_*$ and extend the loss
integral from $x-1$ to $p_*-1$. In the complete lower estimate for
$xq(x)$ we may increase $j(x)$ to $U(x)$, since the loss integral is
Lipschitz in this cost with constant at most
$\int_0^{p_*-1} e^{-z}\dd z<1$.

\paragraph{A finite test.}
Combining this calculation with \eqref{lifetime} and multiplying the conditional loss by the void probability gives
\begin{align}
 G_x(z)&=\big[e^{-z}(2+x-U(x)-(1+\beta)z)-e^{-p_*}\big]_+,\notag\\
 xq(x)&\ge3.30-U(x)-\int_0^{p_*-1}
 \max\big\{(1-z/p_*)G_x(z),\,G_x(z)-(z/p_*)e^{-p_*}\big\}\dd z .
 \label{nearest}
\end{align}
The integrand is convex in $x$ on each affine piece of $U$.
It is also convex in $z$. Indeed where $e^{-z}(a-dz)-e^{-p_*}>0$
with $d>0$ the second derivative is $e^{-z}(a-dz+2d)>0$, and the
function decreases to its zero. Its positive part is therefore convex
and decreasing. Multiplication by the nonnegative decreasing affine
function $1-z/p_*$ preserves convexity here. The maximum in
\eqref{nearest} preserves it as well.

The trapezoidal sum on twelve equal subintervals is consequently an
upper estimate. Subtract it from $3.30-U(x)$. The result is concave
on each piece, so comparison with a linear function of $x$ requires
only the four endpoints, counting both values at $1.4$. The entries
below are lower bounds for this result divided by $x$.
\begin{center}
\begin{tabular}{@{}crrrr@{}}\toprule
$\beta$ & $1$ & $1.4$ (left)& $1.4$ (right)& $p_*$\\\midrule
$0$    & .300000 & .278061 & .267858 & .226765\\
$.22$  & .300000 & .282047 & .271832 & .239394\\
$.239$ & .300000 & .282390 & .272105 & .240415\\\bottomrule
\end{tabular}
\end{center}
For each rational argument $u$, the Taylor polynomials of $e^{-u}$
of degrees 15 and 16 bound it below and above. Use $e^{-9/4}=(e^{-9/8})^2$
in Lemma~\ref{mandatory}. These rational comparisons prove successively
$q>.22$, $q>.239$ and $q>.2404$.
\end{proof}

For example, moving an isolated rejected height from $1.50$ to
$1.60$ reduces $j$ by more than $.02404$, by integration of the
derivative. This is a statement about changing the location of the
old point. It does not represent a saving that can be claimed at
every rejection. Section~\ref{insertion} uses the estimate only
where the singleton term occurs in a lower bound for the new continuation value.

\subsection{Interpolation of the value for a single rejection}
We use two different interpolation inequalities. The second one
controls the error of a chord near $b$.

\begin{lem}\label{interpolation}
For $V\ge2.30$, $j$ is concave on $[0,1]$. If also $j(k)>1+k$ for
$k=1.60$, then $j(x)-7x^2/16$ is concave on $[k,\infty)$. In
particular, for $k\le a<x<d$,
\begin{equation}\label{chord-bound}
 j(x)\ge \frac{(d-x)j(a)+(x-a)j(d)}{d-a}
                -\frac7{16}(x-a)(d-x).
\end{equation}
\end{lem}
\begin{proof}
With one old height $x\le1$, the first fresh offer below one costs
at most three if reached. Rejection costs at least $V+2/e>3$.
We may thus minimise over a common class of rules accepting this
first offer if active. For each fixed rule in the class, compensation
gives $\Pr(Y<x)=x\E\tau$. Its cost $\E R+1-x\E\tau$ is affine in
$x$. Taking the infimum gives concavity.

For $x\ge k$ the first arrival below $k$ must likewise be accepted
on survival. Its continuation cost is at least $j(k)>1+k$.
Compare the two integrands in \eqref{clipform} for $x,x+h$, $h>0$,
including their indicators of survival. The first integrand can exceed the
second only on the void below $k$ through $t$. The part where there
has already been a point in the swept strip costs at most
$e^{-kt}th$ in expectation. Otherwise, as long as the rule at $x$
is active, that at $x+h$ is active too. Outside the strip the
immediate stopping costs agree and moving the old point upwards cannot increase the cost of rejection.

In the diagonal value we move two copies. Under the optimiser for
the two higher copies, a future choice in the swept strip must occur
before the first later arrival below $k$. By compensation its
probability is at most $h\int_0^r e^{-ks}\dd s$. The same rule is
admissible for the two lower copies. This bounds the difference in values
by twice that probability. The immediate cost changes by $rh$.
Writing $\alpha=(1-e^{-k})/k$, we obtain
\[
 q(x)-q(x+h)\le h\int_0^1 e^{-kt}
 \left(t+r+2\frac{1-e^{-kr}}k\right)\dd t
 =h\left(\alpha+\frac2k(\alpha-e^{-k})\right)<\frac78h .
\]
Thus the derivative of $j(x)-7x^2/16$ is nonincreasing.
\end{proof}
The six preliminary values in the numerical supplement already give
$j(1.60)\ge2.697731$. The sharper table in Section~\ref{baseline}
is unnecessary for this hypothesis.

\section{Successive insertions above an old height}\label{insertion}

\subsection{The excess cost of one more rejected score}
Set $W(A)=\sum_{x\in A}e^{-x}$ and $F=J-W$. In the Poisson
coordinates of Section~\ref{stc} the contribution of the void
probabilities is affine in the extra intensity,
\[
 \E F(A+N_u\delta_p)=\E J(A+N_u\delta_p)-W(A)-u e^{-p}.
\]
The growth condition holds since $0\le J(A+n\delta_p)-J(A)\le n$.
Differentiating at $u=0+$ gives the excess insertion cost
\[
 D_p F(A)=J(A+\delta_p)-J(A)-e^{-p}\ge0.
\]
The sign follows from the void comparison of \cite{GC}.
On the event that the strip below $p$ is empty, the additional
mark contributes one to the final rank under every rule. The
expected cost excluding that mark is at least $J(A)$. After this
change of coordinates the Bellman minimum at $x$ becomes
\[
 \min\{S(H,x),J(H+\delta_x)\}-W(H)
 =\min\{S(H,x)-W(H),\,F(H+\delta_x)+e^{-x}\}.
\]
Subtracting the same quantity from both costs preserves the loss
from either decision.

We seek a positive lower bound for $D_p F(A)$ when $A$ has $n$
points. We assign part of the loss from rejecting each eligible offer
to this increment and call that part a \emph{payment}. A schedule
specifies the payments as functions of the history. The rule might
stop before some of these offers appear.
The next proposition gives a condition under which the bound also
accounts for the expected payments after selection.

\begin{prop}[Payments above a fixed height]\label{sched}
Fix $s>0$. Consider offers $y>s$ with no earlier fresh point below $s$.
At each such offer take a nonnegative payment bounded by the excess cost of
rejecting in the problem with $n$ old marks at $s$. Compute the payments on
the full stream, including arrivals after a selection. Write $\beta_n(s)$
for a lower bound on their expected sum. Impose the following condition at
each possible selection above $s$, with remaining duration $r$. The payment
there and the conditional expected sum of all later payments together must
be bounded by $1-e^{-rs}$. Then
\begin{equation}\label{multi-insert}
 D_pF(A)\ \ge\ (p/s)\beta_n(s)
 \qquad(0<p\le s,\ \operatorname{supp} A\subset[0,s],\ |A|=n).
\end{equation}
The count $|A|$ includes multiplicities. The schedule is chosen
before the fresh process is observed.
\end{prop}

\begin{proof}
Use an arbitrary rule in the problem with the additional mark $p$.
Its cost less $J(A)+e^{-p}$ splits into the excess under $A$ and the
extra old-mark cost above the void probability. Prior to selection the
first part pays for the rejection losses under $A$ by Bellman comparison.
Moving every old point up to $s$ cannot increase continuation cost, and
at $y>s$ it leaves the immediate cost unchanged. Thus the same payments
are covered, even before multiplication by $p/s$.

The second part equals the probability of selecting above $p$ and having
a fresh point below $p$ somewhere in the full stream. At a selection
above $s$, this event has conditional probability at least
$1-e^{-rp}\ge(p/s)(1-e^{-rs})$, by concavity. A selection below
$s$ rules out all later payments. These estimates cover the entire
remaining scaled sum. Taking the infimum over rules proves \eqref{multi-insert}.
\end{proof}

Let $B_n(u)=\max_{s\ge u}(u/s)\beta_n(s)$ on any certified table,
taking zero for an empty set. Given $x_1\le\cdots\le x_m$,
insertion in this order gives
\[
 J\left(\sum_{i=1}^m\delta_{x_i}\right)\ge
 J(\delta_{x_1}+\delta_{x_2})
 +\sum_{i=3}^m\{e^{-x_i}+B_{i-1}(x_i)\},\qquad m\ge2 .
\]
The payments are additive because each one bounds a different increment
of $F$. Within one increment take the maximum over complete schedules.
For three marks of height $1.5$ the additional term
$B_2(1.5)$ alone is at least $.066977318699$ beyond the void cost.

\subsection{Computing a schedule}
A schedule specifies a nonnegative payment at every eligible arrival
and a bound on the future payments that must still be covered. The
case $n=1$ in Proposition~\ref{sched} starts the construction. Before
the other fresh points are included, the continuation cost with one old mark
$u$ and offer $v$ is at least
$\max\{j(u)+e^{-v},j(v)+e^{-u}\}$.
A previously established two-mark estimate may strengthen this bound.
Each new schedule uses only schedules already evaluated. The accompanying programs specify the finite choices for the two-mark calculation.

\paragraph{Two passes over the table.}
For each new upper endpoint $s$ consider an eligible offer with remaining
duration and height bounded above by $r_1,y_1$. Put $u=r_1s$, $v=r_1y_1$.
To bound the continuation cost from below, move the old marks
and the offer to $u$ and $v$, respectively. Let $b_k=B_k$ from the preceding pass, using the regenerated
two-mark table for $b_1$ throughout, and initially $b_k=0$ for $k\ge2$.
For $n\ge2$, before adding other fresh points, a lower bound on the
advantage of stopping over optimal continuation is the maximum of
\begin{align*}
 &j(v)+n e^{-u}+(u/v)\sum_{k=1}^n b_k(v),\\
 &j(u)+(n-1)e^{-u}+e^{-v}+b_1(v)+(u/v)\sum_{k=2}^n b_k(v),\\
 &j(u)+(n-1)e^{-u}+e^{-v}+\sum_{k=1}^{n-1}b_k(u)+b_n(v)
\end{align*}
less $1+n+v$. These three bounds insert the offer first, second or
last. For each mark inserted after the offer, the permitted endpoints
are $s'\ge v$, giving $(u/v)b_k(v)$. In particular $b_1(u)$ in the
last line bounds the excess insertion cost for two coincident marks
before the offer is inserted. A pair containing $v$ requires a schedule
with endpoint at least $v$.
The program replaces $j$ by its certified lower bound. Other fresh points
contribute their void costs, less one for each earlier fresh point below
the offer.

Both passes use heights of step $1/120$ through eight. The first
uses $N=240$ time intervals and $120s=156,162,\ldots,774$. The
second uses $N=480$, $120s=156,159,\ldots,384$, then
$396,408,\ldots,900$. Both compute $2\le n\le7$. The
second pass gives the following lower estimates in units of $10^{-12}$.
\[
\begin{array}{c|rrr}
n&s=1.5&s=2&s=3\\\hline
2&66977318699&42660249223&16104004165\\
3&48597501250&32028642831&12243299526\\
4&37243373278&25282810802&9732796994\\
5&29643231783&20649179859&7980252690\\
6&24243972720&17271314895&6691512516\\
7&20246605538&14699880284&5704315226
\end{array}
\]

\paragraph{Payment and reserve.}
In each time and height rectangle use a cap $h_0$ for fresh records and
$0\le h_1\le h_0$ otherwise. Use the lower bound on the advantage
of stopping. The payment is its positive part truncated at the
relevant cap. The provisional levels, before truncation to
available capacity, are $(g+9w\nu)_+$ and $(g-1+w+\lambda w\nu)_+$,
where $g$ is the signed bound above, $w\le e^{-v}$ and
$\nu=(1-r_1)/r_1$. The values of $8\lambda$ are $0,2,3,4,6,7$ on
successive ranges of $120s-1$ starting at $120,187,210,221,266,305$.
These choices affect efficiency only.

Given a selection at height $z>s$, a subsequent payment requires
a void below $s$ until its arrival. Its possible excess over $h_1$
requires a record, hence a void below the left height endpoint $y_0$
and $y_0\le z$. For each future cell of area $d$ and minimum time
separation $a$, reserve
$d h_1 e^{-as}$ together with $d(h_0-h_1)e^{-ay_0}$ if $y_0\le z$.
In the same time interval take $a=0$. Sum the reserves, including the
entire current cell, and add $h_0$ in the selection cell. At every
height index the code checks the result against
$1-e^{-r_0(s-1/120)}$ with lower remaining duration $r_0$.
Above the mesh only the sum of all reserves is required.
Rounding the reserves upwards verifies the capacity condition.

\paragraph{Payment integral.}
Given the lower void and $m$ intervening points in $(s,y)$, their
heights are independent uniforms on that interval. The conditional
contribution of each to the continuation is bounded below in a coupling
by $Y=w(1+dU+d^2U^2/2)$ for a uniform $U$, where
$d=r_1(y_1-s)$. Indeed $r(y-(y-s)U)$ is increasing in $r,y$.
The process above $y$ contributes at least $wT$, where
$T=\sum e^{-z}$ over points of intensity $\nu$ on the positive axis.
Thus $X=g-m+\sum Y+wT$ bounds the advantage of stopping from below. For a cap $h$, a mean
lower bound $\mu$ and variance upper bound $D$, use
\[
 {\mathbb E}\min(h,X_+)\ge
 \max\left\{0,\frac{\mu+h-\sqrt{(\mu-h)^2+D}}{2}\right\}.
\]
This follows from $\min(h,X)=(X+h-|X-h|)/2$. Also use any deterministic
lower bound after clipping. For $\nu>0$ use the spacing coordinates
of Section~\ref{stc} with $B=0$ and $\lambda=\nu$. Then
\[
 T=C(1+C'(1+T')),\qquad C=e^{-E_0/\nu},\qquad C'=e^{-E_1/\nu}.
\]
Here $C,C'$ are independent with distribution function $x^\nu$ on
$[0,1]$. The remaining gaps give an independent copy $T'$ of $T$.
On the $j$th of $m_0$ equal probability intervals the
$k$th moment of $C$ is
$\nu\{j(j/m_0)^{k/\nu}-(j-1)((j-1)/m_0)^{k/\nu}\}/(\nu+k)$.
Use $m_0=8$ for $C$ and $m_0=2$ for $C'$. The remaining sum has
$\mathbb E T'=\nu$ and $\operatorname{Var}T'=\nu/2$. For $\nu=0$ simply take $T=0$.
Take the better of the conditional and unconditional estimates and
multiply by the area and by the lower probability
$e^{-(1-r_0)y_1}((1-r_1)(y_0-s))^m/m!$.
Every omitted contribution is nonnegative.
The integer scale is $10^{12}$, with variance numerators at scale
$10^{24}$. The code rounds the polynomial coefficients down before
computing both moments of that same polynomial, and bounds the square
root upwards by integer comparison.

\subsection{Order statistics in a high band}
The feasible rule of Section~\ref{policy} partitions the heights.
It may accept an offer in an \emph{active bin}, where it uses counts
and relative positions. In a \emph{high band} it rejects every offer
and retains the count. We explain how to use the additional
information supplied by the order statistics in such a band.

After the offer and the first old position, insert the remaining
marks in increasing order. Hold old marks at the upper remaining
fraction $Q$ and the offer at the actual remaining fraction $Q_0\le Q$.
This can only reduce the continuation cost. In the one-mark
comparison the increment $j(Q_0y)-j(Qy)$ is
at least $.24(Q-Q_0)y$ on $1\le Q_0y\le Qy\le1.6916$ because
$-j'\ge.24$ there by Theorem~\ref{slope}. The immediate cost decreases by $(Q-Q_0)y$.
For an active bin take a uniform lower bound on $B_n$ throughout its
height interval. For a high band divide the height range into 64
equal parts. At a given rank let $f_g$ be a lower bound on $B_n$
over the entire band up to endpoint $g$, $1\le g\le64$, in
nonincreasing order. These bounds use the maximum of the ratios
$\beta_n(s)/s$ for $s$ at or above the right endpoint of each cell
of mesh $1/120$, multiplied by its lower height. Outside the tables
take zero. For the $z$th smallest of $m$ positions in the band, with
fractional coordinate $U_{(z)}$, the expected addition is bounded below by
\[
 f_{64}+\sum_{g=1}^{63}(f_g-f_{g+1})
             {\mathbb P}\{U_{(z)}\le g/64\}.
\]
If one labelled point is in stratum $i$ of $M$ equal strata numbered
from zero, the probability equals
\[
 {\mathbb P}\{\operatorname{Bin}(m-1,g/64)
    +\operatorname{Bern}(\min(1,\max(0,Mg/64-i)))\ge z\}
\]
with independent variables. Compute the tails by recursion with
downward rounding over the independent Bernoulli trials. Here
$M=8,4,1$ in the three bands. The void costs are included separately. Every conditional addition enters before the
outer positive part.

\section{A complementary payment at the first lower arrival}
\label{sec:below}
Consider an additional mark $p$ with all the old marks in $A$ at or below $p$. Let $a$ be the largest height in $A$, and suppose at least $k$ of these marks have height at least $d$, with $k=1$ or $2$. Define
\[
 L(u)=\int_u^\infty K(w)\dd w=
 \begin{cases}2-u+u^2/6,&u\le2,\\4/(3u),&u>2,\end{cases}
 \qquad r=1-t .
\]
For $y\ge a$ put
\begin{align*}
 m&=1+k+ry-7/3-kK(rd)-K(ry),\\
 G_{k,d}(y)&=\int_0^1
 \max_{h\in\mathcal H}
 e^{-th}\frac{[m-(t/r)L(r(y+h))]_+}{\max(m,e^{-ry})}\dd t ,
\end{align*}
where $\mathcal H$ is a finite set of nonnegative shifts containing zero. The value at $r=0$ is set to zero. Each integrand is between zero and one and is nondecreasing in $y,d$. To check monotonicity, write the positive ratio for $m>0$ as
$(1-\mu/m)_+\min(1,m e^{ry})$ with $\mu=(t/r)L(r(y+h))$.

\begin{thm}\label{extra}
Let $F$ and $B_n$ be as in Section~\ref{insertion}, with $n=|A|$. For any collection of schedules obeying the capacity condition there,
\[
 D_pF(A)\ \ge\ B_n(p)+e^{-p}\int_a^p G_{k,d}(y)\dd y .
\]
\end{thm}
\begin{proof}
On the whole fresh stream, even after the rule has stopped, consider the first offer $(t,y)$ below $p$, if it exists. Retain the event $a<y<p$. The joint density is $e^{-tp}\dd t\dd y$. Conditionally on this event the earlier process above $p$ has intensity $t$ in the height coordinate. Write
$Z=\sum_{w>p}K(rw)$ over these earlier points.

If still active at this offer, the rule can accept or reject. Acceptance contributes at least $(m-Z)_+$ to the loss in \eqref{regret} for $A$. Indeed the immediate cost contains all $n$ old marks. Under the reference continuation, each of the specified $k$ marks contributes at most $K(rd)$, each other mark at most one, and the rejected offer contributes $K(ry)$. The same lower bound applies if selection occurred earlier. Such a selection was higher than $p$, had more time left and had a subset of the earlier fresh points as its past. These changes raise the lower bound on stopping cost and reduce the upper bound on continuation cost.

On rejection while active at this point, a subsequent void below
$p$ forces the eventual choice above $p$. Its conditional probability
at rejection is $e^{-rp}$. We check that it has not already been used
to pay for \eqref{multi-insert}.
Write $\tau$ for selection, $Y$ for the selected height and
$\sigma_u$ for the first fresh arrival below $u$, with value $\infty$
if there is none. The excess cost of inserting $p$ beyond $e^{-p}$
contains the probability of $\{Y>p,\ \sigma_p\le1\}$. For a
schedule based at $s\ge p$, its payments at and after selection
can be nonzero only if $\tau<\sigma_s$ and $Y>s$.
The conditional capacity $(p/s)(1-e^{-rs})\le1-e^{-rp}$, where
$r=1-\tau$, pays for them from
\[
 \{\tau<\sigma_s,\ Y>s,\ \sigma_p\le1\}.
\]
This event is disjoint from rejection at $\sigma_p$ followed by
a void below $p$. The latter event has conditional probability
$e^{-p(1-\sigma_p)}$ at that rejection. On the alternative branch
$\tau\le\sigma_p$ the complementary estimate spends only the
acceptance loss. The schedule before $\tau$ uses only rejection
losses. This proves additivity before conditioning on the location
of the first lower point. One may then take the best schedule for each insertion.

On the retained event we may therefore add the expectation of
\[
                      \min\{e^{-rp},(m-Z)_+\}.
\]
The minimum
may be taken at the first lower arrival, before the later observations
are revealed.

Impose also the absence of earlier points in $(p,y+h)$ if $y+h>p$. Its conditional probability is at least $e^{-th}$. The conditional mean of $Z$ on this event is at most $\mu$. For $m>0$, $z\ge0$ and $c>0$,
\[
 \min(c,(m-z)_+)\ge \min(1,c/m)(m-z)_+ .
\]
Apply Jensen's inequality to the last positive part, multiply by $e^{-tp}$ and use $e^{-rp}\le e^{-ry}$. This gives at least
$e^{-p}e^{-th}(m-\mu)_+/\max(m,e^{-ry})$ per unit area. If $m\le0$ the estimate is zero. We may maximise over $h$ pointwise since each choice bounds the same conditional expectation. Integrating and then taking the infimum over rules proves the assertion.
\end{proof}

\subsection{Summing over consecutive heights}
For $x_1\le x_2\le\cdots\le x_m$ with $x_1\ge d$, define
$N^+(y)=\min\{x_i:x_i>y\}$, with $\min\emp=\infty$ and $e^{-\infty}=0$. The extra terms from the third mark onwards sum exactly to
\begin{equation}\label{next}
 \sum_{i=3}^m e^{-x_i}\int_{x_{i-1}}^{x_i}G_{2,d}(y)\dd y
   =\int_{x_2}^\infty G_{2,d}(y)e^{-N^+(y)}\dd y .
\end{equation}
This is a change of variables on the ordered history, with no independence requirement. It is monotone under insertion of further marks above $x_2$, because the next larger height can only decrease. The part from the second mark is bounded below by
\[
 e^{-x_2}(x_2-x_1)G_{1,x_1}(x_1).
\]
Equal heights give zero interval length. Their contribution through $B_n$ remains available. More generally,
to use a bound for finitely many points of an infinite list, omit the
rest or add their void probabilities. This follows by monotonicity
of $F$ under finite insertions and by monotone convergence applied
to the void costs.

\subsection{Evaluating the bound along a feasible rule}
We follow the feasible policy of Section~\ref{policy} and bound the masses of rejected offers from below. At each rejection counted here the offer is below all old marks and at least one old point is in the same bin. We condition on the counts and on the strata used by the policy. We hold all older points at the upper remaining fraction $Q$ of the time panel. The actual scaled offer remains below them. The smallest possible scaled mark is at least $1.45/1.14>1.27$, so take $d=1.27$ in \eqref{next}. The two-mark comparison uses the same type of schedules above the larger mark. Its void charge and the schedule increment are retained when the second-mark term is added.

\paragraph{The offer bin.}
A pair payment tabulated at $s$ is available at the exact top
$z$ of a bin lying in $[s-1/120,s]$ because the capacity was
checked at the left endpoint. At $p\le z$ rescale that payment by
$p/z$. The tangent to $e^{-p}$ then gives the additional slope
$e^{-z}-\beta_1(s)/z$ in the deficit $z-p$.

Let $w$ be the width of the offer bin and let $Y$ denote the
fractional position of the offer within it. If an earlier cutoff
excluded the fraction $c$ of this bin, the first old position is $O=c+(1-c)U$. A counted singleton event satisfies
$f+(1-f)U<Y<O$, with $f=0$ or $1/2$, $0\le f<c<1$ and $U$ uniform before the restriction. Given $Y$, the gap $O-Y$ is uniform between
\[
 \ell=(c-Y)_+,\qquad u=(c-f)(1-Y)/(1-f).
\]
For a two-point event $f=0$ and $U<Y<O\le U_2$. The gap density is proportional to $1-Y-(O-Y)$ on the same interval, since the next auxiliary position ranges from $O$ to one. Its mean is
\[
 \frac{\ell+u}{2}-\frac{(u-\ell)^2}{6(2(1-Y)-\ell-u)}
 \ \ge\ \frac{2\ell+u}{3}.
\]
This follows by integrating the linear density, with a point mass
interpreted by continuity. The singleton mean is $(\ell+u)/2$. Both bounds decrease with $Y$. Multiply the right-endpoint bound by $Qw$, by the lower exponential at the top of the bin and by the lower value of $G_{1,x_1}(x_1)$ at the lower offer endpoint. The actual remaining fraction of the offer can be smaller than $Q$, which only increases the gap.

\paragraph{Higher bins.}
Discard the nonnegative integral up to the right edge of the offer bin. Split each higher bin into 32 equal cells. Integrate $G_{2,d}$ at the lower endpoints and $e^{-N^+(y)}$ at the upper endpoints. For a high band with $n$ independent uniform marks define $p_{ij}$ to be the probability that cells $i+1$ through $j$ are empty. If a labelled mark is uniform in a fractional subinterval $I$, then for $n>0$
\[
 p_{ij}=\left(1-\frac{|I\cap(i/32,j/32]|}{|I|}\right)
 \left(1-\frac{j-i}{32}\right)^{n-1}.
\]
In the unconditional case $I=[0,1]$. Let $c_*$ be the conditional lower bound for the next exponential from the bands further up, starting at zero above the last visible band. At grid point $i$ use
\[
 \sum_{j=i+1}^{32}e^{-z_j}(p_{i,j-1}-p_{ij})+p_{i,32}c_*
\]
with $z_j$ the scaled right endpoint of cell $j$. For $n=0$ carry $c_*$ unchanged. Conditional on the report and its labels, disjoint high bands have
independent auxiliary positions. For an occupied active bin, each
true position dominates its auxiliary uniform position. If an
auxiliary point is above the cut, the corresponding true point is also
above it. Otherwise one can still use the contribution of the next band. The probability all lie below grid point $i$ is at most $(i/32)^n$. A lower bound is therefore
$(1-(i/32)^n)e^{-z_{32}}+(i/32)^n c_*$, since $c_*\le e^{-z_{32}}$. After processing this bin, carry $e^{-z_{32}}$ to the next lower bin. The conditional projections use the same strata as the other terms in the rejection inequality. All contributions enter before taking the positive part.

\paragraph{Arithmetic.}
Use $\mathcal H=\{0,1/8,1/4,1/2,1,3/2,2,3,5\}$, 256 equal time cells and height spacing $1/500$. The integrand defining $G$ decreases with time, since $m$ and $e^{-th}$ decrease, while $\mu$ and $e^{-ry}$ increase. Use right time endpoints and round the height down. Work at scale $10^{12}$ with products in signed 128-bit integers. The exponential is bounded using
$(1-z/2^{24})^{2^{24}}\le e^{-z}\le(1+z/2^{23})^{-2^{23}}$
on the ranges used, rounding outwards at each step. Add the lower bound for the contribution of the offer bin to the margin on the 4096-cell offer grid. Replacing each margin by the minimum through that cell restores a nonincreasing sequence and can only weaken the bound.

\section{The loss of accepting an offer}\label{sec:accept}
\subsection{A comparison using only the old ranks}
For a given history $H$ and scaled offer $x$, abbreviate $S=S(H,x)$
and $J_x=J(H+\delta_x)$. We need an upper bound for the acceptance
loss $(S-J_x)_+=(-\Delta_*(H,x))_+$ in the first integral of
\eqref{payment}. Fix $0\le\theta\le1$ and put $n=N_H(x)$.
For a rule selecting height $Y$ with fresh rank $R$, split its cost as
\[
 (1-\theta)R+\theta\big(R+\ind_{\{x<Y\}}\big)
       +N_H(Y)+(1-\theta)\ind_{\{x<Y\}} .
\]
Let $W_\theta$ be the infimum of the expectation of the last two
terms. Taking the infima of the three parts separately gives
\[
 J_x\ge (1-\theta)V+\theta j(x)+W_\theta .
\]
Take $c=2.303160\le V$ as established in Section~\ref{baseline}
and let $j_*(x)\le j(x)$. Since $S=1+x+n$, we obtain
\[
 (S-J_x)_+\le(n+d-W_\theta)_+,\qquad
 d=1+x-c-\theta(j_*(x)-c).
\]
Any further certified increase in the lower bound for $J_x$ reduces
$d$ by the same amount. We fix these deductions on the given
history before interpolating. Thus the question is how far the
cost of the old ranks can fall below the target $n+d$.

To compute a lower bound for $W_\theta$, first consider a finite
list of weighted heights, and denote the weighted count below $y$ by
$N(y)$. Let $w(t)$ denote the minimum expected cost with $t$ units of
time remaining when we ignore the rank among new arrivals. The terminal charge if all opportunities are
missed is the total weight. One may always select above the last mark
at this cost, or approach the terminal choice by using an arbitrarily
short final interval. Conditioning on the first point below the last
mark gives
\[
 w(0)=\text{total weight},\qquad
 w'(t)=-\int_0^\infty (w(t)-N(y))_+\dd y .
\]
The speed is piecewise linear in $w$, with slopes given by the ordered
heights. For an infinite list each finite truncation gives a lower
bound. We use their increasing limit only in this direction.

\subsection{The acceptance loss in spacing coordinates}
We use $B$ for the constant scaled threshold on a cell $[l,h]$
and $\eta>0$ for a spacing parameter in the calculation below.
For $l>1$ and an offer $x<B$, condition on
the $n\ge1$ predecessors below $x$. We retain their sum $T$, and the
inserted offer with static weight $\alpha=1-\theta$. The remaining
weight $\theta$ of the offer is charged with the same fraction of the
fresh rank in the singleton comparison. Thin the history between $x$
and $B$ to the intensity at $l$, keep up to four points, and move the
$k$ retained points to $B$. Thin the process above $B$ to intensity
$\lambda=l-1$. All these operations can only decrease the static cost and
leave the immediate cost unchanged. Conditional on the counts used
so far, the points above $B$ have the representation
\[
 B+\lambda^{-1}\sum_{i=0}^{j}E_i,\quad j\ge0,
 \qquad E_i\ \text{independent with law }\mathrm{Exp}(1).
\]
These are the spacing coordinates of Section~\ref{stc}.
By \eqref{split} insertion splits one gap and preserves the
lengths of all the others. The whole sequence determines all the upper points.
To estimate the descent time we shall retain a single weighted sum
$X$ of the gaps. Section~\ref{alternating} will also keep the first
gap separately.

Write $W=T+\alpha x+kB$. At static cost level $n+\alpha+k+s$,
$s\ge0$, the speed of descent is
$W+Bs+\lambda^{-1}\sum_{i\ge0}(s-i)_+ E_i$. Indeed on each unit
interval the slope is the next ordered height. By Cauchy--Schwarz
with weight $(s+\eta)^{-2}$, the time to reach $n+\alpha+k$ is at least
\[
 \int_0^\infty\frac{ds}{W+Bs+\lambda^{-1}\sum_i(s-i)_+E_i}
 \ \ge\ \frac{6\lambda}{z+X},\qquad
 z=\lambda(B+2W/\eta),\quad X=\sum_{i\ge0}\frac{\eta^2 E_i}{(\eta+i)^2}.
\]
For example, $\int_i^\infty(s-i)(s+\eta)^{-4}ds=1/[6(\eta+i)^2]$.
For a list truncated after $m$ upper points the integrand agrees
up to level $s=m$ and vanishes beyond that level. Increasing $m$
therefore gives the left-hand integral. In the implementation $\eta$ is half the integer indexing the moment table.

Let $r$ be the remaining unit time after subtracting the deterministic
descent from $n+\alpha+k$ to the loss target $n+d$, with $d\le\alpha$. The refinement is omitted if this condition fails. If $r\le0$
the charge is zero. Let $f(t)$ be the descent below the target over
time $t$ in the relaxed static comparison. The speed at level $n+y$
is $(T+uy)_+$ below $y=0$ and $T+xy$ for $0\le y\le\alpha$.
Here $u$ is a lower bound for the arithmetic mean of the
predecessors. At level $n-j$, the sum of the smallest $n-j$ heights
is at most $(n-j)T/n$, proving the upper speed bound by interpolation.
The function $f$ is increasing and concave, with $f(0)=0$. Set
$a_0=6\lambda/r$, $D=a_0-z$ and $Y=(X-D)_+$. Indeed,
$(r-6\lambda/(z+X))_+=rY/(a_0+Y)$. The expected loss is therefore
at most $\E f(rY/(a_0+Y))$.

\paragraph{The distribution of the weighted sum.}
For $\xi>0$ put
\[
 w_i=\frac{\eta^2}{(\eta+i)^2},\qquad
 C_i=\frac{2\Gamma(2\eta+i)}{\Gamma(\eta)^2(\eta+i)i!}.
\]
The two quantities required for the conditional expectation are
\[
 \Pr(X>\xi)=\sum_{i\ge0}(-1)^i C_i e^{-\xi/w_i},\qquad
 \E(X-\xi)_+=\sum_{i\ge0}(-1)^i C_i w_i e^{-\xi/w_i}.
\]
Indeed partial fractions of the Laplace transform for $0\le i\le n$
give the same coefficients multiplied by
\[
 \frac{\Gamma(\eta+n+1)^2}{\Gamma(n-i+1)\Gamma(2\eta+i+n+1)} .
\]
This factor is at most one by log convexity and tends to one at fixed
$i$. Gaussian decay in $i$ dominates the polynomial growth of $C_i$.
When $\eta\ge1$, $\xi\ge \eta/4$ and $i\ge4\eta$, the ratio of successive
absolute terms is at most $(3/2)e^{-5/2}$. Thus for the integer
and half-integer parameters used here the sums through $4\eta$ and
$4\eta+1$ enclose the answers. Below the table a probability is bounded
by one and the convex function $\xi\mapsto\E(X-\xi)_+$ by the chord to its value at
zero. For $D\le0$ the full mass and moment are $1$ and $\E X-D$.

\paragraph{Conditioning on the weighted sum.}
For a partition of $\{X>D\}$ let $p_I=\mathbb P(X\in I)$ and
$m_I=\mathbb E[Y{\bf1}_{\{X\in I\}}]$. Then
\[
 \mathbb E f\left(\frac{rY}{a_0+Y}\right)
 \le\sum_{I}p_I f\left(\frac{r m_I}{a_0 p_I+m_I}\right).
\]
Intervals of zero probability contribute zero. The inequality
follows from conditional Jensen applied to the increasing concave
composition. To see why upper bounds on both inputs suffice, put
$g(y)=f(ry/(a_0+y))$. The summand $p_I g(m_I/p_I)$ increases with
$m_I$ since $g$ is increasing. It also increases with $p_I$ since
$g(0)=0$ and concavity makes $g(y)/y$ nonincreasing for $y>0$.
At an endpoint $a\ge D$ the two tail inputs are
$\mathbb P(X>a)$ and $\mathbb E(X-a)_++(a-D)\mathbb P(X>a)$.
Subtract lower tail estimates from upper tail estimates to bound
each interval, including the final unbounded interval. Refining the
partition decreases the exact conditional Jensen bound. With rounded
inputs or nonnested partitions, take the smaller complete estimate.

The implementation uses the tabulated two-sided tail enclosures on
the $1/40$ mesh. For one predecessor the new cut offsets in mesh
units from $\lceil40D\rceil$ are
\[
 5,10,\ldots,50,\ 60,70,80,90,100,\ 
 120,140,160,180,200,\ 225,250,275,300,340,400,480 .
\]
For two and three predecessors they are
$8,18,30,44,60,80,105,130,165,205,260,360$.
In both cases raise cut indices to at least $10\eta$, omit indices
beyond the table and keep the unpartitioned bound as well.
We minimise over the available complete bounds and the admissible values of $\eta$.

\paragraph{The order of averaging and rounding.}
With predecessor sum $T$, count $n$ and positive static offer weight
$\alpha$, fix the true mean $\sigma=T/n$ when $n>0$. At level $n-j$
the sum of the smallest $n-j$ heights is at most $(n-j)\sigma$.
Linear interpolation gives the speed majorant $(T+\sigma y)_+$
at level $n+y$ for $y\le0$. Above zero the successive slopes are
$x,B$ and the ordered upper heights. Thus at variable sum $t$ the
negative speed $-(t+G(y))_+$ is jointly concave. A convex combination
of two solutions is a subsolution at the corresponding combination of
the sums. Consequently the final level is concave and the positive
shortfall from a fixed target is convex in the sum.

This calculation requires fixing the slope and target on the true
history \emph{before} randomising the sum. Round each predecessor independently to its two neighbouring
multiples of $\Delta$ with its mean preserved. Write $u$ for any
common lower bound on the true mean in the cell. At rounded sum $j\Delta$
we may then reduce the slope to $\max(u,j\Delta/n-\Delta)$ and use
$\min(nx,j\Delta+n\Delta)$ as an upper bound on the true sum.
In the multiple-predecessor test first take the strongest valid
deduction on that true history among the sites reachable by rounding.
The site calculations weaken this fixed deduction. In the
one-predecessor test both sites are averaged before minimising over
the fraction allocated to the singleton. The two subtractions use
disjoint counts. Only the class with no retained point between $x$
and $B$ is further refined in the two- and three-predecessor test.

The table index is $2\eta$. At fixed target, when rounding the offer
contribution $u_0=\alpha x$ down, use the sum of the deterministic
descent times. Its derivative with respect to $u_0$ is
\[
 \frac{1/x-1/B}{T+u_0}+\frac{1/B}{T+u_0+kB}\ge0 .
\]
The upper spacing denominator instead uses an upper enclosure for
$u_0$.

\paragraph{Accounting for the history events.}
For $n=1$ the two interpolation sites for the predecessor in each
physical cell are combined with upper masses before minimising over
the allocation $\theta$. This keeps the allocation independent of the
auxiliary rounding. In this calculation $x\ge1.2$ and the tested
intervals cover $1.3\le v\le2.85$. For $n=2,3$ take $\theta=0$,
$x\ge1.3$, $k=0$ and $1.3\le v\le4$. Use joint mass at least
$10^{-5}$ for the rounded sum and count. The cells for both tests
retain the same height and time interpolation allowances across all alternatives.

To see why these calculations can be added, consider the actual
integer subtractions from the common affine upper bound. On a group
with lower weight $w$, baseline charge $R$ and refined alternative
$R'$, the subtraction is the downward product of $w$ and
$(R-R')_+$. Replace $R'$ by the minimum of $R'$ and the new complete
alternative, then subtract the previous integer deduction from the new one.
Events of different predecessor counts are disjoint. A term omitted
in the initial rounding can be left out or charged conservatively
against the original affine upper bound. For a height interval of length
$\Delta x$, let $g_0,g_1$ denote the total decreases at its two
endpoints in integer units. The integrated charge is the smaller
of a right-endpoint estimate and a trapezoid with error allowance,
rounded up. Its decrease is at least
\[
 \left\lfloor\Delta x\min\{g_1,\lfloor(g_0+g_1)/2\rfloor\}\right\rfloor .
\]
The two programs use this inequality separately. Their results
can be added since the minimum of two linear forms is superadditive.
Finally recompare all competing subinterval and whole-panel estimates
before rounding each dyadic total upwards.

In units of $10^{-12}$ the upper bounds for the two affected bands are
\[
\begin{array}{c|rrr}
 v&\text{Before projection}&n=1\text{ revised}&n=1,2,3\text{ revised}\\ \hline
{}[1,2]&3164559130&3149831224&3144991783\\
{}[2,4]&2121525580&2120298950&2113956789
\end{array}
\]
The one-predecessor calculation uses $1168$ subintervals and saves
$15954536$ units. The two- and three-predecessor calculation uses
$1536$ subintervals and saves another $11181602$ units. Thus the
upper bound on the total acceptance loss in the finite range decreases from $6050694615$ to
$6023558477$ units.

\section{Rejection losses in dense histories}\label{sec:dense}
We now estimate the rejection integral in \eqref{payment} for
$16\le v<128$. Its main term comes from a single calculation over all
offer heights. The first estimate uses the change of sign of the
advantage of stopping relative to the reference rule. We then obtain
a further deduction by improving the continuation itself.

\subsection{An integral over all offers}
Write $B=1.86$, $D_*=2.50$, $\lambda=v-1$ and
$c_v=1/2-1/(6v)$. On $[B,\infty)$ the intensity $\rho_v$ equals
$\lambda$, and everywhere
$0\le\lambda-\rho_v(p)\le(B/p-1)_+$. Write
$\Delta_{\rm ref}(x)=\Delta_{\rm ref}(H,x)$ for the given history $H$. With $c=c_v$ and $g_x(p)=K(p)-\ind_{\{p<x\}}$,
put
\[
 \Delta_{\rm ref}(x)=4/3+K(x)-x+\sum_{p\in H}g_x(p),\qquad
 Z(x)=\Delta_{\rm ref}(x)+c-K(x).
\]
Replacing $J(H+\delta_x)$ by $P(H+\delta_x)$ in \eqref{payment}
leaves the integral
\[
 \mathcal R(v)=\int_B^2\E \Delta_{\rm ref}(x)_-\dd x+\int_2^\infty\E \Delta_{\rm ref}(x)_+\dd x ,
 \qquad u_-=\max(-u,0).
\]
\begin{prop}\label{energy}
For the above intensities,
\begin{equation}\label{square}
 \mathcal R(v)\le
 \frac{\E Z(2)^2-\E (Z(B)_-)^2}{2v}
 -\frac{\lambda}{2v}\int_B^\infty\E(c-|\Delta_{\rm ref}(x)|)_+^2\dd x .
\end{equation}
\end{prop}
\begin{proof}
The slope of $Z$ between consecutive points is $-1$, and every point
gives a downward jump of size one. Integrate the increase of
$Z_-^2/2$ below two and the decrease of $Z_+^2/2$ above two.
Let $h(u)=u_-$ on the first interval and $h(u)=u_+$ on the second.
Let $\zeta=\Delta_{\rm ref}(x)$ before inserting a point at $x$.
The left and right limits of $Z$ at the inserted point are
$\zeta+c$ and $\zeta+c-1$.
The expected change per unit length in the indicated direction is
therefore the expectation of
\[
 h(\zeta+c-K(x))+\lambda\int_0^1 h(\zeta+c-u)\dd u.
\]
Take a supporting line to $h$ at $\zeta$, with slope $s$. Its contribution
is $vh(\zeta)+s(vc-\lambda/2-K(x))=vh(\zeta)+s(1/3-K(x))\ge vh(\zeta)$
on the respective intervals. The uniform integral leaves at least
$\lambda(c-|\zeta|)_+^2/2$ above that line. Indeed on the opposite side
of the corner the area of the triangle is $(c-|\zeta|)_+^2/2$ or
$(1-c-|\zeta|)_+^2/2$, and $1-c\ge c$. At zero choose either
one-sided supporting line. Integrating to a finite upper endpoint,
discarding its nonnegative square and increasing the endpoint proves
\eqref{square}.
\end{proof}

\subsection{A uniform bound on the derivative of the density}
In the next comparison we replace one average of the density of
$\Delta_{\rm ref}(x)$ by another. A uniform derivative bound controls the error.
\begin{lem}\label{density}
For $B\le x\le D_*$ the law of $\Delta_{\rm ref}(x)$ has a continuously
differentiable density $p_x$ and
\[
                  \lambda\|p_x'\|_\infty\le1.66417851<1.70 .
\]
\end{lem}
\begin{proof}
Let $L_x(t)$ be minus the logarithm of the modulus of the
characteristic function. The Poisson exponential formula gives
\[
 L_x(t)=\int_0^\infty(1-\cos(tg_x(p)))\rho_v(p)\dd p.
\]
We claim that, for $t\ge0$,
\[
 \lambda^{-1}L_x(t)\ge
 \begin{cases}
 .10t^2,&0\le t\le3,\\
 .50,&3\le t\le8,\\
 .37\sqrt t,&t\ge8 .
 \end{cases}
\]
For the first range replacing $x$ by $B$ can only reduce the integrand.
On $[B,x)$ we have $1-K(p)\ge K(p)$ and both angles in absolute
value are at most $3<\pi$. At $B$ the largest jump magnitude is
$.62$. Direct integration, using the bound on the missing intensity,
gives
\[
 \lambda^{-1}\int g_B^2\rho_v
 \ge \frac{28}{27}-B+\frac{B^2}3-\frac{B^3}{54\lambda}>.32 .
\]
Now $1-\cos u\ge.35u^2$ for $|u|\le2$.
For $3\le t\le8$ use $1\le p\le B$, where
$\rho_v(p)\ge\lambda-1$ and $1\le tp/3\le 2\pi-1$, so
$1-\cos(tp/3)\ge.45$. For both remaining ranges the part above
$D_*$ contributes, per unit $\lambda$, at least
\[
 \sqrt{t/3}\left(z^{3/2}/3-z^{7/2}/84\right),\qquad 0\le z\le tK(D_*).
\]
This follows by substituting $u=tK(p)$ and integrating
$(u^2/2-u^4/24)u^{-3/2}$ up to $z$. Take $z=.64$ in the middle
range, adding the contribution of $[1,B]$, and $z=1.70$ in the last.

Differentiating the inverse Fourier integral introduces a factor of
frequency. In particular
\[
 \lambda\|p_x'\|_\infty\le\frac{\lambda}{\pi}
             \int_0^\infty t e^{-L_x(t)}\dd t .
\]
The integrability of both the characteristic function and its
frequency-weighted modulus follows from the three estimates.
With $a=.37$, $h=\sqrt8$ and $r=(a\lambda)^{-1}$ the last range gives
\[
 \lambda\int_8^\infty t e^{-a\lambda\sqrt t}\dd t
 =\frac{2}{a}e^{-h/r}(h^3+3h^2r+6hr^2+6r^3).
\]
Here $t=u^2$ produces the cubic $2u^3$. Enlarging the range to
start at $u=2.82$ and using $\lambda\ge15$ bounds this contribution
by $.00002355$. The first two contributions are at most $5$ and
$(55/2)15e^{-7.5}$. Division by $\pi$, with the rational lower
bound from ten terms of the alternating series for
$4(\arctan(1/2)+\arctan(1/3))$, gives the stated estimate.
\end{proof}

\subsection{The law at a crossing}
To use the last term in \eqref{square} we need to know how often
the margin is close to zero. We estimate this from the probability
that the decreasing process $Z$ crosses zero between $B$ and $D_*$.
Write $\Delta_v=\Pr(Z(B)>0)-\Pr(Z(D_*)>0)$. We use the probability
measure $\nu_c$ with density $k_c(u)=3(c-|u|)_+^2/(2c^3)$.
\begin{lem}\label{cross}
For $B\le x\le D_*$ put
\[
 \omega_x=\frac{\lambda\,\mathrm{Unif}[-c,1-c]
             +\delta_{K(x)-c}}{v}.
\]
With $W_1$ the first Wasserstein distance,
\begin{align}
 \Delta_v &=v\int_B^{D_*}\int p_x(u)\,\omega_x(\dd u)\dd x,\label{crossid}\\
 \frac v\lambda W_1(\omega_x,\nu_c)&\le .15742084<.16 .\label{dist}
\end{align}
Consequently the last term subtracted in \eqref{square} is at least
\begin{equation}\label{deduct}
 \frac{\lambda c^3}{3v^2}\big(\Delta_v-.64\cdot1.70\cdot.16\big).
\end{equation}
\end{lem}
\begin{proof}
At a jump the two limits of $Z$ straddle zero if
$-c<\Delta_{\rm ref}(x)\le1-c$
in the process before insertion. This accounts for the uniform part
of \eqref{crossid}. The continuous slope $-1$ contributes the
density $p_x(K(x)-c)$. More explicitly, replace the indicator of
the positive half-line by a smooth increasing approximation with
derivative a mollifier. Integrate along the linear pieces, insert the
jumping point for the sum of differences and take the limit. The
uniform integrable Fourier bound of Lemma~\ref{density} justifies the
limit in the continuous term. The jumps on this interval have finite
mean count.

For $U$ of law $\nu_c$, couple its sign and absolute quantile with
those of a uniform variable on $[-1/2,1/2]$. The absolute quantiles
are $c(1-(1-s)^{1/3})\le s/2$ and $s/2$ for $0\le s\le1$.
The mean distance is $1/4-c/4$. Translation by $1/(6v)$ gives
the required uniform law. For the atom set $d=|K(x)-c|$. Integration
of the density gives
\[
 \E|U-d|=d+\frac{(c-d)^4}{4c^3}\le .291 .
\]
The expression increases in both arguments for $0\le d\le c$.
Use $d\le1/2-K(D_*)$ and $c\le1/2$. Coupling the two parts of the
mixture separately and multiplying by $v/\lambda$ yields
\[
 \frac v\lambda W_1(\omega_x,\nu_c)
 \le\frac14-\frac c4+\frac{1}{6v}+\frac{.291}{\lambda}
 \le .15742084 .
\]
The factor $v/\lambda$ is required because \eqref{crossid} has
coefficient $v$, whereas the derivative bound is $1.70/\lambda$.
In \eqref{crossid} replacing $\omega_x$ by $\nu_c$ thus changes the
answer by at most $(D_*-B)1.70\cdot.16$. Since
$\E(c-|\Delta_{\rm ref}(x)|)_+^2=(2c^3/3)\int p_x\,\dd\nu_c$, restriction to
$[B,D_*]$ gives \eqref{deduct}.
\end{proof}

\paragraph{Evaluation of the reference integral.}
For $j=1,2$ define the missing moments
\[
 D_j(v)=\int_0^\infty p^j(\lambda-\rho_v(p))\dd p
 =\frac{\int_1^v w^{j-1}B(w)^{j+1}\dd w}{(j+1)v^j}.
\]
For $x\ge B$, $\E Z(x)=(2-x)v+4/3+c-2+D_1(v)/3$.
Consequently
\[
 \E Z(2)^2=10\lambda/27-D_2(v)/9+(-2/3+c+D_1(v)/3)^2 .
\]
The endpoint means at $B,D_*$ are respectively at least $.14v+.34$
and at most $-.50v+.44$. Indeed $B(w)\in[1.74,1.86]$ and
$B(w)=1.86$ from $2$ to $v$. Integrating $g_x^2$ against the
dominating constant intensity gives variance bounds $.34\lambda$
and $.604\lambda$. Cantelli's inequality therefore gives
\[
 \Delta_v\ge
 \frac{(.14v+.34)^2}{(.14v+.34)^2+.34\lambda}
 -\frac{.604\lambda}{(.50v-.44)^2+.604\lambda}.
\]
For the negative square in \eqref{square}, condition on centred
counts and use convexity of the squared negative part. The calculation
subdivides each of 144 time panels into four pieces, with lattice
scales 200 before $v=32$ and 150 thereafter. The integrated upper bound
from \eqref{square} is $539\,926\,589$ units of $10^{-12}$.
The next comparison reduces this amount.

\subsection{Joint comparison of feasible continuations}
Write $\zeta=\Delta_{\rm ref}(x)$. The constants $c,d$ below depend
on the action and on the offer cell. In the thinned process on a
time cell $[l,h]$ we now use rate $l-1$.
For $z=2.005,2.010,\ldots,2.600$ accept the first point of height
below $z$ in a fresh unit strip until time $1-2/z$, then switch to
the reference rule if still active. Put $\pi=\exp(2-z)$. The expected rank in the
fresh strip and the tail of the selected height under this rule are
\[
 R_z=(1+z)/2+\pi(5/6+(z-2)/3),\qquad
 G_z(p)=(1-\pi)(1-p/z)_++\pi K(2p/z).
\]
Indeed before the switch the selected height is uniform on $[0,z]$
and, on survival, the earlier observations above $z$ contribute
$(1-2/z)\int_z^\infty K(2p/z)\,dp=(z-2)/3$. Integrating the
immediate rank against the first arrival density gives $R_z$.
At rejection we can choose the better of this continuation and the
reference rule. This reduces the positive part of the reference
advantage by $\min(\zeta,D_z)_+$, where
\[
 D_z=7/3-R_z+(K-G_z)(x)+\sum_p(K-G_z)(p).
\]
We estimate the minimum after adding contributions from several
parts of the history.

\paragraph{Separate the common part.}
Write $H(p)=K(p)-1+p/3$, $L=2.6$, and take $0<k=k_z<1$,
$\delta=\delta_z\ge0$ such that
\[
 k\ge1-(3-\pi)/z,\qquad k+\delta\le1-\pi z^2/4 .
\]
Use offer intervals $[a,a']\subset[1.86,L]$ of length $.005$. Put
\begin{align*}
 c&=k(4/3+K(a')-a'),\\
 d&=7/3-R_z+
 \begin{cases}H(a)-ka'/3,&a'\le z,\\ kK(a'),&a\ge z,\end{cases}
 \qquad d_0=\min(c,d),\\
 f(p)&=k(K(p)-{\bf1}_{p<\max(a',z)})
        +{\bf1}_{a'\le p<z}\min(k,(1-k)H(p)),\\
 u(p)&={\bf1}_{\max(2,a')\le p<z}\,[k-(1-k)H(p)]_+,\\
 w(p)&={\bf1}_{a'\le z,\ 2\le p<a}(1-k)H(p)
                  +{\bf1}_{z\le p<L}\delta K(p).
\end{align*}
With $F_z=d_0+\sum f(p)$ we have
\[
 k\zeta\ge F_z+c-d_0+\sum u(p),\qquad
 D_z\ge F_z+d-d_0+\sum w(p)+\delta\sum_{p\ge L}K(p).
\]
For the first inequality, on $[a',z)$ the indicator of a predecessor
vanishes. For the second use $K-G_z\ge H-kp/3$ below $z$, and
$K-G_z\ge(k+\delta)K$ above $z$. In particular $u,w$ have disjoint
supports. Below two $f=-kp/3$, while above $L$ we have $f=kK$.
Since $\int K=2$ and $H(p)=0$ up to two,
\[
 \int_0^\infty f(p)\dd p=-k(a'-2)_+-\int_0^\infty u(p)\dd p\le0 .
\]
Thus the upper enclosure for $\int u$ is used in the common term
and the lower enclosure in the separate nonnegative surplus.

\paragraph{Conditioning on common counts.}
On $[2,\infty)$ retain a process of intensity $\lambda=l-1$ by
independent thinning. Let $Z$ be the sum of $K$ over retained marks
above $L$, with mean $\mu=4\lambda/(3L)$ and variance
$\sigma^2=16\lambda/(27L^3)$. In the sums of $u,w$ use the retained
marks, with optional further thinning to round their means $m,n$
down. Write $C=c-d_0+m$ and $D=d-d_0+n+\delta\mu$. The extra
term common to both inequalities has conditional mean, given the
outer processes below two and above $L$, at least
\[
 g_z\min(1,Z/\mu),\qquad
 g_z=\tfrac12\left[C+D-
 \sqrt{(C-D)^2+km+(k+\delta^*/3)n}\right]_+ .
\]
Here $\widehat\pi\ge\pi$ is the exponential upper bound used to
choose $k\ge1-(3-\widehat\pi)/z$ and
$\delta^*=1-\widehat\pi z^2/4-k\ge\delta$.
Indeed $u\le k$, and
\[
 (1-k)H(z)=k+\delta^* K(z)-
 (k-1+(3-\widehat\pi)/z)z/3\le k+\delta^*/3.
\]
First replace $Z$ by $\mu$ in the minimum of the two nonnegative
surpluses and multiply by $\min(1,Z/\mu)$. This is a lower bound.
The two remaining Poisson sums are independent and have variances
at most $km$ and $(k+\delta^*/3)n$. Use
$2\min(s,t)=s+t-|s-t|$ and Cauchy--Schwarz.

Condition now on thinned counts in disjoint intervals below two and
above $L$. Let $Y$ be their centred sum with coefficients equal to
the interval means of $-p/3$ and $K(p)$, respectively, under uniform
sampling. Under this conditioning the mean of $F_z$ is at least
$b_z+k_zY$, where
\[
 b_z=d_0+(h-1)\int f(p)\,dp+
       k_z\frac{1.74^2+1.86^2(l-2)}{6l}.
\]
Indeed the missing intensity $(v-1)-\rho_v$ is supported below $1.86$
and has first moment $(2v)^{-1}\int_1^v B(t)^2\,dt$ for the
comparison threshold $B$. The displayed fraction bounds one third of
this moment from below.

Order the actions by increasing $k_z$, add the zero action, and
put $\bar g_z=\min_{i\ge z}g_i$ and
$\eta_*=1-\sigma/(2\mu)$. The mean saving is at least
\[
 \mathbb E\max_z\{b_z+k_zY+\eta_*\bar g_z\}.
\]
To prove this, choose the largest maximiser of the displayed
affine functions. Its slope and $\bar g_z$ are nondecreasing in
$Y$. Conditional on the low counts, both this last coefficient and
$\min(1,Z/\mu)$ increase upon insertion of a high point.
Consequently their covariance is nonnegative. Equivalently,
condition on the high counts and use the product measure inequality
for increasing functions of independent counts, proved by the
independent-copy identity in one variable and induction. The
conditional expectation of the clipped high sum increases in each
count by coupling through insertion of a uniform point. Its mean
is at least $\eta_*$ by $\mathbb E(\mu-Z)_+\le\sigma/2$.
This proves the assertion. Only after this comparison do we contract
individual high coefficients towards zero. To see the direction of
the comparison, condition on the sum $w$ of the other terms and let
$X$ be the independent centred term. For convex $\varphi$ and
$0\le a\le1$,
\[
 \E\varphi(w+aX)\le(1-a)\varphi(w)+a\E\varphi(w+X)
 \le \E\varphi(w+X).
\]

\paragraph{Conditional moments in Poisson coordinates.}
To estimate the gain on a grid, we group counts that give the
same weighted sum. We need both the mass of each group and the
moments of the counts within it. Let $N_i$ be independent Poisson
counts with means $u_i$ and let $k_i$ be positive integers. Put
$L=\sum_i k_i N_i$, $p_s=\Prb(L=s)$ and $p_s=0$ for $s<0$.
An insertion into bin $i$ increases $L$ by $k_i$. Thus
\eqref{intensity}, applied to the indicator of $L=s$, gives
\[
 \partial_i p_s=p_{s-k_i}-p_s,\qquad
 \E[N_i\ind_{\{L=s\}}]=u_i p_{s-k_i}.
\]
Applying the multiplication identity a second time yields
\[
 \E[N_i(N_j-\delta_{ij})\ind_{\{L=s\}}]
       =u_i u_j p_{s-k_i-k_j}.
\]
For $i=j$ we add the first moment to recover the ordinary
second moment. Dividing by $p_s>0$ gives conditional moments.
In particular, we can evaluate the covariance of two costs on the
same history, as required in Section~\ref{two-decisions}.

Multiplying the first moment by $k_i$ and summing gives the recursion
\[
 p_0=e^{-\sum_i u_i},\qquad s p_s=\sum_i k_i u_i p_{s-k_i}
 \quad(s\ge1).
\]
For signed weights we apply the recursion separately to the positive
and negative groups, using absolute weights, and convolve the two
independent laws with the appropriate signs. Zero weights may be
omitted from the distribution of $L$.

\paragraph{Directed evaluation.}
With $M=64$ take low intervals centred at $3j/M$ of length $3/M$
contained in $(0,2)$, at constant rate
$(l-\max(1,1.86/p_{\rm left}))_+$. Above $L$ take inner intervals
on the $10^{-8}$ grid where $MK$ lies between
$j-1/2+1/(6j)$ and $j+1/2+1/(6(j+1))$. Keep each interval
$[s,t]$ only if $4/(3st)\ge j/M$, then use $j/M$.
Round retained intensities integrated over each bin down to
multiples of $10^{-5}$. The positive recurrence for Poisson sums
and integer convolution give lower masses on the lattice.
Truncation is valid since the zero action is present. All line
intersections are found by integer division. In the integrals split
at two and enclose the root of $(1-k)H=k$ by 36 bisections.
The primitive above two is $-4/(3p)-p+p^2/6$. All constant terms
and estimates of the additional term are rounded down before use.

Use lower weights for the time cells, given by
$(\lfloor10^{12}s(l)\rfloor-\lfloor10^{12}s(h)\rfloor-1)/(1.86\cdot10^{12})$
for the survival probability $s$. In units of $10^{-12}$,
conditioning on the counts alone saves $1\,301\,515$ relative
to the coarser estimate. Including the additional term common to both
comparisons raises the total saving to $2\,549\,164$ and improves
all 144 panels. Compared with the earlier deduction of $924\,908$ units the gain
is $1\,624\,256$ units. The intermediate upper bound for the dense
part of the rejection integral is $539\,926\,589-2\,549\,164=537\,377\,425$. Section~\ref{two-decisions} replaces
this entire bound.

A separate evaluation uses a $10^{-16}$ cost mesh and $10^{-22}$
probability mesh, exact rational intersections of the competing
lines, and an alternating series for the action costs. All 144
row estimates exceed the retained deductions by 2 to 116 units
before time weighting. The cumulative deductions through reciprocal
times $32,64,128$ agree after rounding to $1\,991\,888$, $2\,449\,387$
and $2\,549\,164$ units.

\subsection{Evaluating a continuation that adapts to new arrivals}\label{sec:adaptive}
The preceding comparisons choose between rules using information
already available at rejection. A continuation can also respond to
points that arrive \emph{after} that decision. To evaluate such a rule
we must remember how many predecessors can beat the eventual
selection, even when the decision uses only their presence or absence.

Work in a fresh unit strip. Fix physical heights
$0<w_0<\cdots<w_J$ and divide time up to $1-r$ into finitely
many intervals. At the start of each interval choose an edge $w_i$
from the current occupancy indicators of bins
$[w_j,w_{j+1})$. Take the first offer below $w_i$ in that interval.
If still active at $1-r$, switch to the reference rule.
One may forget indicators or reveal higher bins on a prescribed
schedule, provided no previous decision inspected or split a
newly revealed bin and all earlier thresholds were below it.
We assume that the bins through $w_J$ have been revealed by the
switch. No point below $w_0$ can have been passed on survival.

\begin{prop}[Transport of probabilities and first moments]\label{adaptive}
Let $P_s$ be the joint probability of reaching state $s$
and still being active. Put $C_{sj}=\E[\ind_{\{s,\ \mathrm{alive}\}}N_j]$,
where $N_j$ counts fresh predecessors in bin $j$. Retain these
moments also for bins whose indicators have been dropped.
For an independent Poisson increment of mean $\lambda$ in bin $j$,
let $T_j$ set its indicator on state columns, acting as the identity
if the indicator is no longer used. Then, with
$D_j=e^{-\lambda}I+(1-e^{-\lambda})T_j$,
\begin{equation}\label{adaptive-step}
 P'=D_jP,\qquad C'_k=D_j C_k+\ind_{\{k=j\}}\lambda T_jP .
\end{equation}
These columns suffice to compute the expected fresh rank and
selected-height tail of the specified rule exactly.
\end{prop}
\begin{proof}
Use the vector of generating functions
$\E[\ind_{\{s,\ \mathrm{alive}\}}\prod_k u_k^{N_k}]$.
Insertion in bin $j$ acts by
\[
 e^{-\lambda}I+
 \big(e^{\lambda(u_j-1)}-e^{-\lambda}\big)T_j .
\]
Evaluation and differentiation at $\mathbf u=\mathbf1$ give
\eqref{adaptive-step}. The last term counts every arrival, even
if the indicator was already set. Dropping an indicator simply
sums the corresponding rows.

For an interval $[t,u]$ and rows choosing $w_i$, survival
multiplies the columns by $e_i=\exp(-(u-t)w_i)$. Apply
\eqref{adaptive-step} to revealed bins above $w_i$ with
$\lambda=(u-t)(w_{j+1}-w_j)$. Initialise a bin first revealed at $t$
just once, with an independent count of mean $t(w_{j+1}-w_j)$. Conditional on the bin counts
and the decisions, positions remain uniform within each bin
because all thresholds are edges.

Write $m_j=(w_j+w_{j+1})/2$. The mass of selections uniform below
$w_i$ increases by $(1-e_i)P_s$. The corresponding contribution
to the mean fresh rank is
\[
 \frac{P_s}{2}\{1+(1-t)w_i-e_i[1+(1-u)w_i]\}
 +(1-e_i)\sum_{j<i} C_{sj}(1-m_j/w_i).
\]
The first term integrates $1+(1-t')w_i/2$ against the density
$w_i e^{-(t'-t)w_i}\dd t'$ on the interval. Earlier rejections
in this interval all exceed $w_i$. A predecessor in a lower bin
beats a uniform selection with mean probability $1-m_j/w_i$.

Let $d_i$ denote the accumulated masses and $d_*=\sum_s P_s$
at the switch. The selected-height tail and terminal rank
contribution are respectively
\begin{align*}
 G(y)&=\sum_i d_i(1-y/w_i)_++d_*K(ry),\\
 R_{\rm term}
 &=d_*\left\{\frac73+(1-r)\int_{w_J}^\infty K(ry)\dd y\right\}
 +\sum_{s,j<J}C_{sj}
 \frac{\int_{w_j}^{w_{j+1}}K(ry)\dd y}{w_{j+1}-w_j}.
\end{align*}
The unseen upper strip has predecessor intensity $1-r$.
For $rw_J\le2$ the last average is simply $1-rm_j/3$.
\end{proof}

If the fresh mean rank is $R_i$ and the tail is $G_i$, the
continuation cost for a prescribed history $H$ is
$R_i+\sum_{y\in H}G_i(y)$, including the offer just rejected
in $H$. Thus the history enters the comparison exactly
even when the new rule sees only occupancy indicators.
The finite calculation closes because the rule is specified and
the rank is additive in the predecessors. Taking the minimum
over all continuations would require a separate argument.

\section{Numerical proof of the bounds}\label{inputs}
An upper estimate of the losses gives a lower bound on $V$
in \eqref{payment}. We then alternate lower estimates for $V$ and
$j$ at a fixed height $p_{\rm L}$. A separate feasible rule gives an upper
bound for $j$ at a larger height $p_{\rm U}$. These two heights and
bounds on $-j'$ locate the crossing $b$. We give two upper
comparisons for $V$. The first uses the losses in \eqref{regret}
and shares its policy construction with the estimate for $j(p_{\rm U})$.
The second evaluates the interval rule from the empty history and
gives the upper endpoint of Theorem~\ref{main}. All costs are
expected ranks. Unless another scale is specified, one integer
unit is $D^{-1}$, where $D=10^{12}$.

\subsection{A starting bound without a prescribed value of the optimum}\label{baseline}
In the initial comparison, substitute a trial value $c$ for the
empty-history value $V$ in the estimate of the loss on acceptance.
Let $R(c)$ be an upper bound on the resulting sum of loss terms.
Since this substitution occurs once and the rule selects with
probability one, the possible shortfall is at most $(c-V)_+$. Thus
\[
 V+(c-V)_+\ge 7/3-R(c).
\]
If the right-hand side exceeds $c$, it is a lower bound on $V$.
At $c=2.29$ the resulting lower bound is $2.295628216492$, sufficient
for the six original singleton tests requiring $2.29562$.  With those
tests available the same argument at $c=2.298$ gives
$2.298285169549$.  The deficit is charged once even when
there are several alternatives. A maximum of lower bounds, each with
the same additive deficit, carries only that deficit. In a convex
combination the coefficients sum to one. In particular the first complete stage
gives $V>2.300231877499$, sufficient for all uses of $2.300094$ at that stage.  The stage immediately before the all-rank
calculation gives $V>2.303160271302$, sufficient for $2.303160$.

In particular Theorem~\ref{slope} is invoked only after the preliminary
lower estimate has been obtained. The derivation in that theorem
is independent of the forward evaluation of the policy.

To check the one-mark estimates we recompute the six tail
contributions on $[8,128]$. The calculation of $1\,416$ rows uses
the difference of the survival probabilities at the two ends of
each cell of constant scaled threshold, divided by that threshold. Lower survival
differences multiply savings and upper ones multiply charges.
For $z=1.60+.06i$, $0\le i\le5$, this gives lower bounds on $j(z)$
in units of $10^{-6}$, namely
\[
 2706680,\quad2686337,\quad2666909,\quad2648507,\quad
 2631201,\quad2614927 .
\]
For a further test put $p_{\rm L}=1.6795$.
The upper bounds on the acceptance loss and the remainder at
$p_{\rm L}$ are $12768771716$
and $182041268$ in units of $10^{-12}$.  The alternative upper bounds on the rejection term
are $80074962968$ and $79981223803$.  Subtracting each
in turn together with the common charges from $(10-p_{\rm L})/3$ gives
$2.680474224048$ and $2.680567963213$.  The first suffices for
the two-mark table and the second enters the first comparisons.
To extend the estimate to nearby heights, we bound $q$ from above using the weaker premise
$j(p_{\rm L})\ge2.679968926375$. The recomputed numerator for the
upper bound on $q$ is
\[
 484389886080346-41541419099419-47804126541403
   =395044340439524
\]
in units of $10^{-15}$.  Thus $.395044340440$ is a valid upward
rounding on $[p_{\rm L},p_*]$.

In particular, for no predecessor and $1.675\le x\le1.690$ we may
use the lower bound $2.680567963213-.395044340440\,(x-1.6795)_+$.
Here monotonicity covers the part to the left of $1.6795$.

\subsection{The first lower comparison for the empty history}
For a cell $[l,h]$ of constant scaled threshold $B$, its weight in \eqref{payment}
is $(s(l)-s(h))/B$. If $m(v)=\lfloor D s(v)\rfloor$, lower and upper
weights are $(m(l)-m(h)\mp1)/(DB)$, with zero available as a lower
bound. Rational power comparisons give the floors. Competing
subdivisions are compared as complete covers. In a separate summation
each interval becomes a directed edge from $l$ to $h$ of cost equal
to its upper charge. A shortest path across the whole band selects
a permissible partition.

In the first band the selected cover consists of 240 eighth intervals, 896 refined intervals and 66 whole panels.

For the finite rejection calculation on $1\le v<16$, let a proposed
continuation $i$ have expected rank $R_i$ in a fresh strip and
selected-height tail $G_i$. At a fixed history the advantage of
stopping relative to this continuation is
\[
 M_i(x,H)=R_i+G_i(x)+\sum_{p\in H}G_i(p)-S(H,x) .
\]
For any report $\mathcal R$ measurable from that history, taking the
minimum of the conditional upper bounds over $i$ bounds the cost of
an admissible continuation. In particular
$\E[(\Delta_*(H,x))_+\mid\mathcal R]\le
 \min_i\E[(M_i(x,H))_+\mid\mathcal R]$.
The signed term in \eqref{payment} is subtracted once. A further
improvement is available at the first proposed selection in a
continuation. At the proposed offer $(H,x)$ we may choose the
better of stopping and continuing under the reference rule.
The resulting gain over stopping is
$(S(H,x)-P(H+\delta_x))_+$. We count only the first
proposal. The calculation bounds this saving after
clipping to the available positive margin, since only that portion
reduces the positive part. There are $1\,232$ panels and $512$
first-proposal tests. The table separates acceptance and rejection charges before these deductions.
\begin{center}
\begin{tabular}{@{}lrr@{}}\toprule
Reciprocal time & Acceptance bound & Rejection bound\\\midrule
$[1,2)$ & $3\,144\,991\,783$ & $11\,175\,781\,685$\\
$[2,4)$ & $2\,113\,956\,789$ & $7\,490\,726\,485$\\
$[4,8)$ & $589\,901\,428$ & $3\,637\,187\,811$\\
$[8,16)$ & $132\,121\,875$ & $1\,260\,560\,858$\\
$[16,128)$ & $42\,586\,602$ & $539\,926\,589$\\
\midrule
Total before deductions & $6\,023\,558\,477$ & $24\,104\,183\,428$\\
\bottomrule
\end{tabular}
\end{center}
For $[16,128)$ the three dyadic acceptance charges are
$35\,626\,396$, $6\,323\,414$ and $636\,792$.
The first four rejection charges total $23\,564\,256\,839$. In the finite range the first-proposal saving is
$1\,174\,546+369\,716=1\,544\,262$ units. The dense saving is
$2\,549\,164$ units. All entries are in units of $D^{-1}$.
The two tails together cost at most $12\,206\,284\,324\,979\cdot10^{-18}$
by Appendix~\ref{tail}.

\paragraph{First lower estimate.}
Substituting the complete charges into \eqref{payment} yields
\begin{align*}
 V&\ge\frac73-
 \frac{6\,023\,558\,477+23\,564\,256\,839-1\,544\,262+537\,377\,425}{D}
 -\frac{12\,206\,284\,324\,979}{10^{18}}\\
 &=\frac{6909592435710025063}{3000000000000000000}
 >2.303197478570 .
\end{align*}
The last strict comparison has margin greater than $8.35\cdot10^{-15}$.
It is made by integer cross multiplication.

\subsection{Using two successive decisions when the past is dense}\label{two-decisions}
The preceding estimate can be improved on $16\le v<128$ by coupling
the current offer with the next offer in a bounded region. Write
$\zeta=\Delta_{\rm ref}(H,x)$. The next offer $y$ below $2.42$ in
scaled coordinates, at relative reciprocal time $u\ge1$, has joint
density $u^{-3.42}\dd u\dd y$. Write $\zeta'=\Delta_{\rm ref}(H',y)$,
where the updated history $H'$ includes the first offer and the
intervening points, and put
$\epsilon=\operatorname{sgn}(y-2)$. Reconsidering just that decision
and reverting to the reference rule on continuation saves
$G=\E[(\epsilon\zeta')_+\mid H,x]$. Thus the reduction in the current
positive part is at least $\min(\zeta_+,G)$.

For $2\le y<2.42$ allow $0\le k\le5$, increased to eight on
$1.7<u<2$. For $1.62\le y<2$ allow $0\le k\le3$. Elsewhere set $k=0$.
Then the conditional mean of
\[
              u^{-1}\big[\min(k\zeta,\epsilon u\zeta')\big]_+
\]
is at most $G$. It is also at most $\zeta_+$, since the mean of $k/u$
is bounded by
$(5\cdot.42+3\cdot.38)/3.42+3\cdot.42\cdot.30/1.7^4<1$.
For conditional mean lower bounds $a_1,a_2$ on the two arguments of
the minimum and an upper bound $L$ on the variance of their difference,
conditional Jensen and Cauchy--Schwarz give the lower estimate
\[
  \frac{[a_1+a_2-\sqrt{(a_1-a_2)^2+L}]_+}{2u}.
\]
Indeed one may subtract constants to reduce both means to their
lower bounds before applying the formula for a minimum. It is
essential to evaluate both advantages on the same history. For example,
when both $z$ and $z/u$ exceed two we have $uK(z/u)=u^3K(z)$.
Matching the coefficients of these upper points reduces the variance
of the difference. For the remaining bins we use the conditional
count moments of Section~\ref{sec:dense}, retaining the same
within-bin position in both costs. Computing separate variances
and omitting the covariance would lose this cancellation.

The initial upper bound from the characteristic function calculation is
$536400232$ units. The $288$ conditional estimates give a deduction
of $17389988$ units, so the new charge is $519010244$ units. This
replaces the \emph{whole} dense term in the preceding calculation.
It gives $V>2.303215845751$.

\subsection{Alternating the two lower estimates}\label{alternating}
The two test heights are $p_{\rm L}=1.6795$ and $p_{\rm U}=1.6886$.
The calculation at $p_{\rm L}$ uses \eqref{payment} with initial history
$\delta_{p_{\rm L}}$. The reference cost is $(10-p_{\rm L})/3=2.7735$. The scaled
threshold is $p_{\rm L}/v$ up to $v=5/4$. The subsequent thresholds are
$1.56$, $1.63$, $1.70$, $1.78$, $1.85$, $1.90$ and $1.87$ on intervals
starting at $5/4$, $11/8$, $7/4$, $2$, $3$, $4$ and $128$, respectively.
The initial observation remains in the history at scaled height $p_{\rm L}/v$.

The policy construction of Section~\ref{policy} is run separately
with one old point at $p_{\rm U}$, for 30 stages. The old point contributes
its exact indicator to the rank at acceptance and its tail probability
to every continuation. Evaluating the expected rank of the policy gives
\begin{equation}\label{j-upper}
                  j(p_{\rm U})\le U=\frac{1549231200538196943}{2^{59}}.
\end{equation}
The fitted coefficients only determine admissible choices. Neither
the rank lower estimate nor a bound on the optimal survival law enters
\eqref{j-upper}.

Here are the intermediate inequalities necessary for using the
sensitivity estimates. With the initial acceptance charge at $p_{\rm L}$
and the signed rejection charge recomputed on the same histories,
\[
 j(p_{\rm L})\ge 2.7735-(12768771716+79439451483+182041268)/D
       \ge2.680939206369.
\]
The larger trial bound on the rejection term $79609980647$ may also be used
to obtain the same lower bound. The lower estimate for $V$ just obtained
exceeds both $2.303201004927$ and $2.303214833832$, the two inputs
for the successive slope calculations. Starting from
Theorem~\ref{slope}, add the insertion estimates in
\eqref{multi-insert} to the lower bound on the diagonal continuation cost
in \eqref{diag}. Conditional on a void, the further upper marks
contribute a sum of exponential charges. Put $z=xt$ and $w=x-z$.
After factoring out $e^{-w}$, the sizes of these charges form
a Poisson measure of intensity $(z/w)\dd y/y$ on $(0,1)$.
Rounding each size to neighbouring grid points with its mean preserved
increases the expectation of the positive part of the deficit.
The calculation uses the mesh $1/192$ after the first comparison.
Integration backwards from the six one-mark bounds, with the
survival bounds of the supplement, gives
\begin{equation}\label{qs}
        q(x)\ge .273985695736,\qquad 1\le x\le p_{\rm U} .
\end{equation}
The calculation tests the entire intervals, using upper integrals of
the clipping deficit. Sampling a derivative only at the grid points
would give no such conclusion.

The following substitutions now use only proved lower estimates.
The acceptance column is an upper bound in units of $D^{-1}$.
For the first and third rows we use the larger trial bound on the rejection
term just described. In the last row we use $79439451483$.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
Quantity & Available lower estimate & Acceptance & Lower bound\\ \midrule
$j(p_{\rm L})$ & $V\ge2.303215$ & $10445797460$ & $2.683262180625$\\
$V$ & $j(p_{\rm L})\ge2.683262180625$ & $5995252684$ & $2.303244151544$\\
$j(p_{\rm L})$ & $V\ge2.303244$ & $10329292946$ & $2.683378685139$\\
$V$ & $j(p_{\rm L})\ge2.683378685139$ & $5929400677$ & $2.303310003551$\\
$j(p_{\rm L})$ & $V\ge2.303244$ & $9925766403$ & $2.683952740846$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The gain from retaining the first spacing.}
In Section~\ref{moving} we retained the first gap to bound $q$.
We now use the same coordinate to estimate the acceptance loss.
In the notation of Section~\ref{sec:accept}, keep $E=E_0$ separately
and set
\[
 Q=B+E/\lambda,\qquad
 Y=\sum_{i\ge0}\frac{\eta^2 E_{i+1}}{(\eta+i)^2}.
\]
The lower bound for the time to descend the upper levels becomes
\[
 D_1(E,Y)=\int_0^1\frac{\dd z}{W+Qz}
        +\frac{6\lambda}{\lambda Q+2\lambda(W+Q)/\eta+Y}.
\]
The integral is the first step. Apply the weighted Cauchy--Schwarz
bound to the remaining levels, now with starting speed $W+Q$ and
initial slope $Q$. In these coordinates $E$ and $Y$ are independent
because they use disjoint sets of exponential variables. On a
rectangle of their values, $D_1$ is convex and decreasing.
To bound $(r-D_1)_+$ from above in conditional mean, use
$r-D_1+(D_1-r)_+$. Apply Jensen to the first difference and
bilinear interpolation at the four corners to the last term.
Dropping this last term on a rectangle meeting $D_1=r$ would give
the wrong direction. This refinement retains more of the history
without changing the stopping rule.

In the first two time bands this calculation uses $7040$ panels.
At lower records we retain up to two successive upper observations. With
one or more predecessors we use the two independent coordinates
above. The following upper charges, in units of $10^{-12}$, show
what these successive comparisons contribute.
\begin{center}
\begin{tabular}{@{}lrr@{}}\toprule
Histories refined & $1\le v<2$ & $2\le v<4$\\\midrule
Before refinement & $3116685990$ & $2113956789$\\
Records & $3115738589$ & $2113956789$\\
Also one predecessor & $3080283318$ & $2109040990$\\
All tested counts & $3071264790$ & $2093525982$\\\bottomrule
\end{tabular}
\end{center}
The reduction of $65852007$ units raises the lower bound on $V$
by $0.000065852007$ with the other charges fixed. It measures
the gain from retaining the indicated spacing information and
using the associated conditional comparisons. Keeping the other three bands gives
$5929400677$. Thus \eqref{payment} yields
\begin{align*}
 V&\ge\frac73-
 \frac{5929400677+23562712577+519010244}{D}
 -\frac{12206284324979}{10^{18}}\\
 &=\frac{6909930010653025063}{3000000000000000000}
 >2.303310003551 .
\end{align*}

\subsection{Locating the crossing}\label{crossing}
Let $L_0=2.683952740846$ be the last lower bound in
Section~\ref{alternating}. We improve the lower bound at
$p_{\rm L}=1.6795$ while keeping the upper comparison at $p_{\rm U}=1.6886$
fixed. In \eqref{payment} write $A_*,R_*,T_*$ for integer
upper bounds on the acceptance loss, the finite signed rejection
integral and the three omitted regions, in units of $D^{-1}$.
Then
\[
 j(p_{\rm L})\ge 2.7735-(A_*+R_*+T_*)/D .
\]
The following table gives the order of substitution. Each row is
valid before using any improvement from a later row.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Comparison & $A_*$ & $R_*$ & $T_*$ & Lower bound for $j(p_{\rm L})$\\
\midrule
Reweighted integrals &9913269768&79439450972&180949194&2.683966330066\\
Conditional switching &9913269768&79432971055&180949194&2.683972809983\\
Adaptive continuation &9913269768&79200048040&180949194&2.684205732998\\
Two spacings and tails &9896529025&79200048040&174721056&2.684228701879\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Choosing a continuation at rejection.}
The first row integrates the acceptance loss at $16\le v<128$
using only $V\ge2.30$ there, rounds the combined acceptance
integral once and recomputes the rejection weights and tails.
In the second row we observe a count capped at three in a band
above the offer cell and whether its first $21/50$ is empty.
This gives seven possible reports. For each we may choose a
different continuation. With $M_i$ the cost of continuation $i$
minus the stopping cost and $E$ a report, we bound
$\E[\ind_E(M_i)_+]$ for each $i$ before taking the least bound.
The reference subtraction in \eqref{payment} is common to all
reports and is made once after summation.

\paragraph{Adaptation after rejection.}
In the third row three band counts capped at two give $27$
reports at the decision. For each report we compare nine rules
of Proposition~\ref{adaptive}. During the continuation the rules
use $26$ time intervals up to $7/8$ and remember the occupancy
of at most nine consecutive bins. The probabilities determine
how often a choice is made. The first moments determine how
much earlier observations contribute to the expected rank even
after a bin has left the window. The calculation
improves $584$ of the $960$ time panels tested on $1\le v<8$.
On each panel we keep the lesser of two complete upper estimates
and leave the later panels unchanged.

\paragraph{Acceptance and omitted regions.}
The last row uses $V\ge2.303310003551$ from
Section~\ref{alternating} and only the \emph{second} row for
$j(p_{\rm L})$. Conditioning on two successive upper spacings sharpens
the acceptance calculation on $5/4\le v<2$. Separate bounds for
high offers, late rejections and late acceptances give the last
column of charges. Section~11 of the numerical supplement gives the meshes,
directions of rounding and contributions by time band.
Thus the lower bound used in the crossing test is
\begin{equation}\label{new-price}
 j(p_{\rm L})\ge L=2.7735-\frac{9896529025+79200048040+174721056}{D}
          =2.684228701879 .
\end{equation}

\paragraph{From continuation costs to the threshold.}
For $p_{\rm L}\le a<d\le p_{\rm U}$ let $W(a,d)$ bound
$\int_a^d(1+q(x))\dd x$ from above. The integral is exactly the
decrease of $j(x)-1-x$. Thus a lower test at $\ell$ and an upper
test at $u$ are
\begin{align*}
 j(\ell)-1-\ell&\ge L-1-p_{\rm L}-W(p_{\rm L},\ell),\\
 j(u)-1-u&\le U-1-p_{\rm U}+W(u,p_{\rm U}).
\end{align*}
For comparison, $q\le1$ would already suffice to enclose the root
between $(L-1+p_{\rm L})/2$ and $(U-1+p_{\rm U})/2$.

For the sharper tests use \eqref{diag}. Start with the mean time
to the first lower offer, stopped at one. Subtract both the lost
time due to earlier upper selections and the diagonal deficit.
The first deduction uses a lower bound on the probability of
having already stopped on the lower void. The second uses feasible
rules to bound the diagonal continuation cost from above. The vanishing
proved in Proposition~\ref{diagonal} justifies adding the deductions.
There are $1000$ survival intervals and $6144$ intervals for the
diagonal term.

\paragraph{Quadrature in intensity coordinates.}
For each fixed schedule let $\mathbf p(t)$ be the probability
vector of the weighted count $L_t$ of earlier points. The number $M_t$
of points with nonzero weight is Poisson with mean $\lambda t$,
where $0\le\lambda\le81$. Conditional on $M_t=m$ the weights have
a law independent of $t$. We claim that for $1\le k\le4$ and $t>0$,
\[
 \norm{\mathbf p^{(k)}(t)}_1
 \le\min\big\{(2\lambda)^k,\ \sqrt{k!}(\lambda/t)^{k/2}\big\}.
\]
The two estimates use the same change of coordinates. In the
first we differentiate by taking insertion differences. In the
second we express the derivative using Charlier polynomials.

Suppose $\lambda>0$. For any sequence with $|a_s|\le1$, set
$f(m)=\E[a_{L_t}\mid M_t=m]$ at any $t>0$. The same function
works for every $t$. Thus $\sum_s a_s p_s(t)=(\mathcal P f)(\lambda t)$.
By \eqref{intensity} its $k$th derivative is
$\lambda^k(\mathcal P\Delta^k f)(\lambda t)$, bounded in absolute
value by $(2\lambda)^k$ even at zero.
For the second estimate recall the monic Charlier polynomials
of \cite[Sec.~3.7, (3.10)]{STC}. They satisfy
\[
 e^{-u z}(1+z)^m=\sum_{k\ge0} C_k(m;u)\frac{z^k}{k!},\qquad
 \E C_k(M_t;\lambda t)^2=k!(\lambda t)^k .
\]
The generating function at $u=\lambda t$ is the ratio of the
Poisson masses at $m$ for times $t(1+z)$ and $t$. Comparing
coefficients gives
\[
 \frac{\mathrm d^k}{\mathrm d t^k}(\mathcal P f)(\lambda t)
   =t^{-k}\E[f(M_t)C_k(M_t;\lambda t)] .
\]
Cauchy--Schwarz and the supremum over $a$ give the claimed estimate.
For $\lambda=0$ the law is constant. We apply the fourth derivative
error bound for Simpson's rule to the smooth inputs for each schedule
before maximising. The numerical supplement gives the remaining
product estimates and the integration over the displacement.

The two tests, rounded outwards, give
\begin{align*}
 j(1.682934045841)-1-1.682934045841
       &\ge 1037634572632\cdot10^{-24},\\
 j(1.687790904771)-1-1.687790904771
       &\le -1240563305702\cdot10^{-24}.
\end{align*}
This proves the assertion about $b$. For the rank calculation we
can retain the weaker lower bound
\[
          j(p_{\rm U})\ge L_0+(p_{\rm U}-p_{\rm L})-W(p_{\rm L},p_{\rm U})>2.680526785174 .
\]
The term $p_{\rm U}-p_{\rm L}$ restores the linear part of the residual.
The decimal places record the directed arithmetic. The accuracy
of the enclosure is measured by its width.

\subsection{Evaluating the first feasible rule}\label{policy}
Put $R=1.14$. Stage $j$ begins at remaining time $1/v$, where $v=R^j$.
Write physical height as $vy$ and elapsed time in the stage as $s/v$.
Then $0\le s\le\tau=1-1/R$, the area element is $\dd s\,\dd y$ and the
current scaled height is $r_s y$ with $r_s=1-s$. Partition the heights into a low
interval $[0,L)$, active bins $[a_i,b_i)$ of widths $w_i$, high bands
ending at $W$, and the unbounded interval above $W$. The basic rule
takes every low offer and passes over every offer above the active
bins. It can use counts and relative positions inside the active bins.

Divide the stage into blocks of length $d$. Offers below $W$ will be
called visible. Let $M\sim\mathrm{Pois}(Wd)$ and $T_k=\Pr(M\ge k)$.
After $k$ visible rejections within a block, a state of mass $\mu$
contributes the following masses to the next step,
\[
 \mu\frac{\Pr(M=k)}{T_k}\quad\text{at block completion},\qquad
 \mu\frac{T_{k+1}}{WT_k}\,\dd y\quad\text{for the next offer at }y.
\]
For a block beginning at $s_0$, the mean remaining fraction at that
offer is
\[
 \bar r=1-s_0-\frac{(k+1)T_{k+2}}{WT_{k+1}} .
\]
Conditional on $M=m\ge k+1$, the mean elapsed time within the block is
$d(k+1)/(m+1)$. Summing gives the formula. It applies separately to
each surviving state because the basic decisions use the block and
arrival index, without consulting the precise times within the block.
For reproducibility, take stages $j=0,\ldots,28$ and
$8-\ind_{\{v>2\}}-\ind_{\{v>3\}}$ blocks per stage. Set $u_i=1.45R^i$.
The low boundary is $u_\ell$ with
$\ell=\ind_{\{v\ge4.1\}}+\ind_{\{v\ge22\}}$. The active bins are
$[u_i,u_{i+1})$ for $\ell\le i<5-\kappa$, where
\[
 \kappa=\ind_{\{v\ge6,\ u_5>2R^2\}}+\ind_{\{v\ge15,\ u_5>2R^3\}}.
\]
Delete the entries $e\le j-\kappa$ from $(3,6,10,15,20,24,26,28,30)$.
After $m$ deletions use the next $3,3,2,1$ entries for
$m=0,1,2,\ge3$, respectively, as high-band right endpoints
$u_{5+e-j}$. The last is $W$.

The decision table chooses acceptances according to the active counts,
within-bin ranks and a fitted continuation score. In an empty bin
the allowed fractions are multiples of $1/16$. At a stage change
divide the heights by $R$. The count in a portion of a high band is
binomial conditional on the band count. Newly exposed regions have
Poisson counts independent of the earlier visible configuration.
The program terminates the finite-state calculation after seven
visible rejections in a block, at the stage limit, on overflow or
at its small-mass cutoff. An exit means switching to a rule that
selects almost surely.

The ordinary exits include accepting at scaled height less than
$C$, for $C\in\{9/5,2,9/4\}$. Conditional on selection, the
remaining fraction has density $Cr^{C-1}$ and the scaled height
is independently uniform on $[0,C]$. As for the reference rule, the
expected rank in the fresh strip and the selected-height tail are
\[
 R^{\rm exit}_C=1+C/2+1/(C^2-1),\qquad
 K_C(p)=
 \begin{cases}
 1-p/(C+1),&p\le C,\\
 (C/p)^C/(C+1),&p>C .
 \end{cases}
\]
For example the past contribution to $R^{\rm exit}_C$ is the integral of
$\int_r^1(x/r-C/u)_+\,\dd u$ against this joint density. Thus
the expected cost of a proposed exit is $R^{\rm exit}_C+\sum_{p\in H}K_C(p)$.
The tails are convex, so upper chords suffice in bins in which
only a first moment is kept. The exact action tables, count caps,
coefficients and exit tests are part of the numerical specification
in the companion archive. The fitted scores select the actions.
The proof uses bounds on the expected costs of those actions obtained by directed rounding.

A change made at a proposed acceptance or exit terminates the
forward propagation on that branch. It does not change the active
paths. We can subtract a difference of two upper bounds for costs
when a new upper bound replaces the old one on the same event.
The difference then measures the improvement in the estimate.
The forward calculation changes accepted decisions and exits first,
then uses \eqref{regret} on actual rejections. Thus a failed earlier
test need not preserve a conditional distribution for another test.
No intervention rule is simulated at these rejections.

The forward calculation has $306\,469\,935$ row visits. The
numerator of the upper bound on expected rank starts at $1\,330\,461\,842\,986\,425\,670$
on denominator $2^{59}$. The successive decreases, in the order
of the cost comparisons on the same events, are
\[
\begin{array}{rrrr}
16\,577\,657\,837\,063 & 2\,298\,042\,418\,342 &
2\,219\,310\,062\,190 & 2\,347\,665\,192\,778\\
11\,961\,766\,834\,851 & 136\,166\,999\,684 &
3\,900\,822\,305\,932 & 446\,100\,605\,584 .
\end{array}
\]
This gives $N_\pi=1\,330\,421\,955\,454\,169\,246$. The policy
guide determines feasible actions. The forward calculation bounds their expected
costs by directed rounding, independently of how well the guide approximates
the unknown optimum.

\subsection{Conditional integration of the rejection losses}
For a report $\mathcal R$ and a lower bound
$g\le\E[\Delta_*(H,x)\mid\mathcal R]$, the conditional mean rejection loss is
at least $g_+$ by Jensen's inequality. We use the disjoint rejections
in the first five policy stages and the conditional laws of
Section~\ref{sec:below}. Outside the visible strip the Poisson
contribution is included in the continuation estimate.
For an additional check on the loss integral, use a fractional
coordinate $U$ uniform on $(0,1)$. Given an earlier rejection above
the cutoff $c$, the rejected point has true within-bin position
$O=c+(1-c)U$. With $0\le f<c$ the eligible
singleton offer $y$ satisfies $f+(1-f)U<y<O$. The unnormalised
density, as a function of $y$, is
\[
 h_1(y)=\begin{cases}
 0,&y\le f,\\ (y-f)/(1-f),&f<y\le c,\\
 (1-y)(c-f)/((1-f)(1-c)),&c<y\le1 .
 \end{cases}
\]
For a pair use the joint order density two on $U_1<U_2$ and impose
$U_1<y<O_1\le U_2$, where $O_1=c+(1-c)U_1$. Integrating in $U_2$ then $U_1$ gives
\[
 h_2(y)=(1-c)\big[(1-((y-c)/(1-c))_+)^2-(1-y)^2\big].
\]
The integrals are $(c-f)/2$ and $2c(1-c)/3$, respectively.
All corners lie on the mesh of $K_0=4096$ cells. For each of 37
modes let $w_i$ be the exact cell integral with a common integer
denominator. If the lower margin is $\beta+v_i$ with $v_i$ decreasing,
find the last strictly positive index $j$. Then the required sum is
$\beta\sum_{i\le j}w_i+\sum_{i\le j}w_i v_i$. In the second evaluator
both numerators are accumulated exactly. It shares the per-cell
margin calculation with the original program. The two implementations
differ in the cell weights, the search and the accumulation.

The first five stages contain $1\,145\,838$ singleton and $73\,793$
two-point rows. The additional integration uses $271\,823\,940$
positive-part evaluations, including conditional high-band tests.
In one version the factor $(c-f)/(1-f)$ remains in the singleton
row mass. In another it is included in $h_1$. This is the same
integral before rounding. Rounding each intermediate product
down at $10^{-12}$ in the latter arrangement gives only
$31\,546\,165$ units. This difference of one unit warrants checking
the order of operations. Keeping the product of the cell average,
bin width and arrival factor to $10^{-18}$ gives at least
$31\,546\,167$ units. Both fine calculations cover the original
$31\,546\,166$ units. We retain this smaller figure for the comparison below.

The checks integrate all $151\,552$ offer weights, compare
$530\,145$ no-point bounds and $309\,582$ order-statistic tails
to exact probabilities, and bound all $9\,002$ first-arrival
ordinates by a separate directed sum. For the latter we enclose
$e^{-1/256000}$ by Taylor degrees three and four, propagate the
enclosures at scale $10^{24}$ and use scale $10^{16}$ in the
integrands.
\begin{center}
\begin{tabular}{@{}lr@{}}\toprule
Rejection comparison in policy stages 0 to 4 & Lower saving in units of $D^{-1}$\\
\midrule
Without the new insertions & $29\,053\,601$\\
Successive payments above the old heights & $30\,315\,062$\\
Including the first lower arrivals & $31\,546\,166$\\
\bottomrule
\end{tabular}
\end{center}
These are successive estimates of the same saving. The last total
is also supported
by separately rounding the two occupancy classes to $31\,459\,479$
and $86\,687$ units. In the final calculation we recompute this
saving with the improved one-mark estimates. The resulting deduction
replaces the last row of the table.

\subsection{An intermediate upper bound from rejection losses}
The comparison can now be made with the lower estimates
for $V,j(p_{\rm L}),j(p_{\rm U})$ just proved. Insert $p_{\rm L},p_{\rm U}$ into the one-mark
table. Use Lemma~\ref{interpolation} between consecutive nodes,
and \eqref{qs} to the left of $p_{\rm L}$. For the first five stages use
the resulting conditional losses in place of the preceding
$31546166$ units. With $P_0=2^{59}$ the two disjoint
parts of the new deduction are $N/(P_0\,10^{18})$ and $M/(P_0 D)$,
where
\[
 \begin{aligned}
 N&=18508900068447598011032727155253,\\
 M&=11061934912269406634640 .
 \end{aligned}
\]
The first comes from integrating the conditional gains, bin widths
and arrival probabilities on the surviving rows. The second comes
from a separate two-mark comparison. For three disjoint later
stages the individual rounded lower bounds are $489488$, $107422$ and $17019$
units. Summing their integer products first and rounding only once
gives $613931$ units. These three stages do not occur among the
first five.

Apply \eqref{regret} to this rule. We have lower bounds both on
the probability of the histories considered and on their conditional
mean rejection losses. Thus
\begin{align*}
 V&\le\frac{1330421955454169246}{P_0}
 -\frac{613931}{D}-\frac{N}{P_0\,10^{18}}-\frac{M}{P_0 D}\\
 &=\frac{1330403081585039763739496921304844747}
 {576460752303423488000000000000000000}
 <2.307881458138 .
\end{align*}
We retain this comparison to show how the insertion estimates
bound the loss of a specified policy. Its numerical value is not
an input to the next calculation.

\subsection{An interval rule for the limiting rank}\label{new-policy}
In Section~\ref{policy} we evaluated a rule and estimated the loss
on some of its rejections. The density $h_1$ above suggests using
the same information at the time of decision. A previous cutoff
can tell us that a new observation is the smallest seen so far in
its bin, even when the stored uniform coordinates alone suggest
the opposite order.

\paragraph{The decision.}
Normalise an active bin to $[0,1]$. If an offer in the empty bin
was rejected above a cutoff $C$, its position conditional on
rejection has the representation
\[
                 X=C+(1-C)U,\qquad U\sim{\rm Unif}(0,1).
\]
The rule keeps $U$ and a label $0\le c\le C<1$. In
selected early bins the label rounds $C$ down to an eighth or a
quarter. Elsewhere it is zero. The comparison position is
\[
                        T=c+(1-c)U\le X .
\]
For example, if $C=5/8$, $c=1/2$ and $U=1/4$, then
$T=5/8$ and $X=23/32$. An offer at $1/2$ lies below both $T$
and $X$, although it lies above $U$. A rule accepting only the first
comparison rank in this bin accepts the offer using $T$ and rejects
it using $U$.

For a new observation $y$ in a bin with $n$ old comparison
positions, its comparison rank is one plus the number of these
positions strictly below $y$. For $0\le q_0\le n$, the rule
accepts the first $q_0$ ranks in full and rank $q_0+1$ only up to
the fraction $\alpha$ of the bin. If $q_0=n+1$ it accepts all offers
in the bin. When there is
one old point the comparison is with $T$. With two or more,
we compare with the ordered uniform coordinates described below.
The loss is the final rank among the true observations in the entire strip. The decision also depends
on the counts in the other bins through the choice of $q_0,\alpha$.

\paragraph{Transport after a rejection.}
A second rejection changes the law of the stored positions.
To use the same rule at the next offer we must recover uniform
coordinates and preserve the direction of the rank comparison.

\begin{lem}[Conditional transport on the ordered simplex]\label{simplex-transport}
Suppose $Z_1<\cdots<Z_m$ in $(0,1)$ have a joint density
nondecreasing in each coordinate on the ordered simplex.
There is a deterministic change of coordinates giving uniform
order statistics $U_1<\cdots<U_m$ with $U_i\le Z_i$ almost surely.
\end{lem}
\begin{proof}
Set $Z_{m+1}=U_{m+1}=1$. Starting with $i=m$ and proceeding
downwards, let $F_i$ be the conditional distribution function of
$Z_i$ given $Z_{i+1},\ldots,Z_m$. At $s<Z_{i+1}$ the conditional
density is proportional to $s^{i-1}$ times a nondecreasing
function of $s$. Indeed, scale the $i-1$ lower points by $s$
in the density integral. It follows that
$F_i(s)\le(s/Z_{i+1})^i$. Thus
\[
                  U_i=U_{i+1}F_i(Z_i)^{1/i}\le Z_i .
\]
The conditional probability transforms $F_i(Z_i)$ are independent
uniforms. The displayed recursion generates the uniform order
statistics, as is seen by conditioning successively on the maximum.
\end{proof}

For a single comparison position $T$ and a new offer $y$, write
$s_1<s_2$ for their ordered values. On rejection the density of this
pair is proportional to
\[
 \begin{cases}
 \ind_{\{s_1\ge c\}}+\ind_{\{s_2\ge c,\ s_1>\alpha\}}, & q_0=0,\\
 \ind_{\{s_1\ge c,\ s_2>\alpha\}}, & q_0=1 .
 \end{cases}
\]
Assigning the old point to either position gives the two terms
in the first line. Only the assignment $T=s_1$ is possible in the
second line. Both densities satisfy Lemma~\ref{simplex-transport}.
For ordinary uniform coordinates the corresponding density after
rejection is proportional to
$n-q_0+\ind_{\{Z_{q_0+1}>\alpha\}}$ when $q_0\le n$,
by exchangeability of the incoming rank. This also covers rejection
into an empty bin. Thus successive applications of the lemma keep
the comparison positions below their paired true points. On
retaining a singleton label we may raise its uniform coordinate
to $T$ because $c\le C$. The label is erased on the next rejection
in that bin. These operations depend only on the observed past.

\paragraph{Choosing the cutoffs.}
Recall the stopping advantage $\Delta_{\rm ref}(H,x)$ from
Section~\ref{comparison}. An adaptive continuation can reduce
this advantage. We used simulations to estimate the gain from
continuation near indifference. The following policy comparison
identity explains the quantity used in the fit.

Let $\sigma$ be a trial rule that can differ from the reference
rule only in a bounded rectangle away from time one. Write
$\mathcal I_\sigma$ for the indices of the offers in that rectangle
visited under $\sigma$, including the selected offer if it lies
there. At each such offer, $H_i$ and $x_i$ are scaled by the
remaining time and $A_i$ indicates acceptance by $\sigma$. Then
\begin{equation}\label{design-residual}
 P(H)-C^\sigma(H)=\E_H^\sigma\!\left[
 \sum_{i\in\mathcal I_\sigma}
 (A_i-\ind_{\{x_i<2\}})\,\Delta_{\rm ref}(H_i,x_i)\right].
\end{equation}
To prove the identity, follow $\sigma$
for the first $k$ opportunities in the rectangle, using the
reference thereafter. Subtract this cost from the cost with
$k-1$ such opportunities. At a reached offer $k$, agreement gives zero
difference. Otherwise, the conditional costs are $S(H_k,x_k)$
and $P(H_k+\delta_{x_k})$, in the order determined by $A_k$.
Thus the expected difference is precisely the $k$th contribution
on the right of \eqref{design-residual}.
Sum and pass to the limit. The number of opportunities has a
finite second moment. Up to the end of the rectangle the old
$K$-mass is bounded by its value at the smallest remaining
fraction, and the Poisson $K$-mass there has a finite second
moment. These bounds justify the limit.

For the final rule $\pi_{\rm I}$ we compare an estimate of
$\Delta_{\rm ref}$ with the fitted continuation gain $D$.
The fit uses nearby rejected heights and a precomputed approximation
$\widehat t$ to the conditional mean arrival time, indexed by stage,
time block and arrival number. Decisions within the block do not
depend on the exact arrival time. Sections~12.1 and~12.6 of the numerical
supplement specify the approximation. The fit is used only to choose actions. For example, in the first block the opening cutoff of
$\pi_{\rm I}$ for a visible observation is $1.6986$.
The corresponding cutoff in \cite[Theorem~68]{Z} is
$1.51(1+.135\cdot60/64)=1.701109375$. If the first point visible
to either rule occurs in both opening blocks at a height between
these cutoffs, the two rules make different choices. This event
has positive probability. These are cutoffs of feasible rules. The optimal initial threshold $b$ lies below both by Section~\ref{crossing}.

\paragraph{Bounding the expected rank.}
We use the moving bins, uniform comparison ranks and pooling of
histories of sinana~\cite[Secs.~35 and~44]{Z}. The interval labels,
the conditional transport on rejection, the fitted decision
function and the schedules used on leaving the table specify our
rule. We start with the empty history and bound the expected rank
of this rule directly. No external numerical bound or assumption
on the accuracy of the fit enters the calculation.

To see how the transport enters the bound, let $\ell=\ell(U)$ be the
length of the accepted part of a singleton bin. It is
$\min(T,\alpha)$ or $\max(T,\alpha)$ in the two cases above.
For the actual old point the integrated excess rank is bounded by
\[
           (\ell-X)_+\le \frac{1-C}{1-c}(\ell-T)_+ .
\]
Indeed $1-X=(1-C)(1-T)/(1-c)$ and $\ell\le1$. Conditional on the discrete history
the mean of $1-X$ is $(1-C)/2$. Thus a first moment of the
old position and the label suffice to bound the mean charge after
pooling. Section~12 of the numerical supplement gives the
corresponding update on rejection, the other rank integrals,
the continuation costs on leaving the table and the integer rounding.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
The table has 36 stages. Each exit uses a feasible rule with
finite expected rank. Each forward update bounds the masses and
moments required for the next charge from above. Induction from
the empty history, with all remaining paths charged at the last
stage, gives after $6\,151\,369\,257$ row visits
\[
  V\le C^{\pi_{\rm I}}(\emp)
     \le \frac{5989430010080493385456808119976503}{2^{111}}
     <2.307044521245114 .
\]
This is a direct bound on the cost of playing $\pi_{\rm I}$.
The lower bound on $V$ follows from Section~\ref{alternating}
and the two inequalities for $b$ from Section~\ref{crossing}.
\end{proof}

\subsection{What is verified}
The numerical supplement details the analytic inequalities, mesh sizes,
rounding rules and error estimates. The calculations start with the
trial values in Section~\ref{baseline} and regenerate fourteen
successive pairs of estimates. Checks at the interfaces include the
input costs, the forward distributions, the conditional integrals and
the survival probabilities. In particular, the initial lower bound
does not rely on an estimate obtained from the final forward calculation.
The earlier policy propagations were regenerated from their original
source code. Selected comparisons, including the tail, spacing and
survival estimates and the endpoint arithmetic, were checked by
separate calculations. A common error in a solver and its specification
could escape this procedure. The argument is computer-assisted and
has not been formalised in a proof assistant.

To reproduce the calculations, follow the instructions in
\href{https://github.com/colena/robbins-boundary/blob/main/Robbins_Joint/README.md}{\texttt{Robbins\_Joint/README.md}}
in the GitHub repository~\cite{repository}. The script
\texttt{assemble.py} assembles the verification archive and checks
its SHA-256 digest.
From the extracted package, \texttt{bash verify.sh} checks
the stored arithmetic, the common inputs and the final intervals.
The upper calculation alone is available in
\href{https://github.com/colena/robbins-boundary/tree/main/Robbins_Joint/Interval_Rule}{\texttt{Interval\_Rule}}.
Running \texttt{python3 verify.py} there regenerates the
coefficients and all 36 stages. The optional pilot is separate.
Section~13 of the numerical supplement gives the commands for
the other regenerations.

\section{The first threshold in a finite sample}\label{finite}
Let $t_{m+1}$ be the optimal first acceptance threshold for $m+1$ uniform
observations and $w_m=m t_{m+1}$ the scaled first acceptance threshold. Using the number of observations
\emph{still to come} is important for a first-order comparison.
Let $F_m(u)$ be the optimal value for $m$ observations with an old
score $u$, so that the first indifference relation is
\[
                 1+w_m=F_m(w_m/m).
\]
For $m\ge1$ there is a unique interior crossing. Indeed $F_m$ is
nonincreasing and $m$-Lipschitz by coupling, $F_m(0)=V_m+1$ and
$F_m(1)=V_m<1+m$. The next comparison uses the time slots of
Gnedin and Carreira \cite[Sec.~5]{GC} with one prescribed observation.

\begin{thm}\label{finite-thm}
We have $w_m\le b$ and $b-w_m=O(\sqrt{\log m/m})$ as $m\to\infty$.
Moreover, if $(\tau_b,Y_b)$ is the optimal fresh selection with old
height $b$, then
\begin{equation}\label{gap}
 \liminf_{m\to\infty}m(b-w_m)
 \ \ge\ \frac{\E[(1-\tau_b)Y_b^2]/2+q(b)b^2/2}{1+q(b)}
 \ \ge\ \frac{9/8+q(b)b^2/2}{1+q(b)} >1.18761 .
\end{equation}
The first expectation may be interpreted in the extended sense.
\end{thm}
\begin{proof}
Divide the Poisson strip into $m$ successive time slots of equal
length. If $Z_i$ is the minimum in slot $i$, then
$1-\exp(-Z_i/m)$ are independent uniforms. Given each minimum,
simulate its time and the remaining process in that slot. One may
then select the slot minimum whenever the simulated Poisson selector
stops in that slot. This decision depends only on the current and
earlier uniforms and independent randomisation, which cannot improve
the infimum. Replacing a selected point by the minimum in its slot and
counting only the minimum in every other slot can only decrease
its rank. The old point contributes at most as much after replacement.
Consequently
\begin{equation}\label{slot}
 F_m(1-e^{-x/m})\le j(x),\qquad
 F_m(x/m)\le j(x)\quad(0\le x\le m).
\end{equation}
This proves $w_m\le b$.

For the reverse comparison take $\delta=\sqrt{8\log m/m}$,
$B=m(1+3\delta)$ and $T=1-\delta$ for large $m$.
Apply the optimal rule for $F_m(x/B)$ to successive heights below
$B$ divided by $B$, switching to the reference rule if still active at $T$.
On this scale the old height is $x/B$. Lowering it from $x/m$ can
only increase the rank of a given selection. By monotonicity and
the $m$-Lipschitz bound, for $0\le x\le m$,
\[
 0\le F_m(x/B)-F_m(x/m)
 \le m(x/m-x/B)=\frac{3\delta x}{1+3\delta}.
\]

The number $M$ of points below $B$ by $T$ is Poisson with mean
$\lambda=BT=m(1+2\delta-3\delta^2)$, so
$\Pr(M<m)\le e^{-(\lambda-m)^2/(2\lambda)}\le m^{-3}$ for large $m$.
Given $M=k\ge m$, the normalised heights are independent uniforms.
Let $U$ be the height chosen among the first $m$ and $R$ its rank
among them. The remaining $k-m$ heights and points after $T$ add
$(k-m+\delta B)\E U$ in conditional mean. Counting heights below
$s/m$ gives $\Pr(mU>s)\le\Pr(R>s/2)+e^{-s/8}$ for $0\le s\le m$
by the binomial lower-tail bound. Thus $m\E U\le2\E R+8=O(1)$,
since $\E R\le F_m(x/B)\le j(mx/B)\le V+1$ by \eqref{slot}.
As $\E[(M-m)_+]\le\lambda-m+\sqrt{\lambda}$, the expected extra
rank on $\{M\ge m\}$ contributes at most
$(\lambda-m+\sqrt{\lambda}+\delta B)\E U=O(\delta)$.

Given $M<m$, selection before $T$ costs at most $m+1+\delta B$
in mean. On survival to $T$, the reference rule costs at most $7/3+1+m+2/\delta$
in mean after averaging the independent past above $B$.
Thus $\{M<m\}$ contributes $O(m^{-2})$ in expectation.
Uniformly for $x$ in compact intervals we obtain
$j(x)\le F_m(x/B)+O(\delta)\le F_m(x/m)+O(\delta)$.
At $x=w_m\le b$, monotonicity of $j$ gives
$0\le b-w_m\le j(w_m)-1-w_m=O(\delta)$.
Without the old point the same argument gives $V=\lim_m V_m$.

For the lower estimate of the gap retain the extra rank from
multiple points in later slots, as in \cite[Theorem~5.2]{GC}.
Put $h_m=-m\log(1-w_m/m)$ and run the optimal Poisson rule for
$h_m$, with selection $(\tau_m,Y_m)$ and slot $i_m=\lceil m\tau_m\rceil$.
Given the selection, each strictly later slot contributes in
expectation at least $Y_m/m-1+e^{-Y_m/m}$ to the difference of ranks.
This is the mean number of lower points less the probability of
at least one. Using the slot minimum for the chosen slot can only
increase the difference. Thus
\[
 m\{j(h_m)-1-w_m\}\ge
 \E\left[(1-i_m/m)m^2\{Y_m/m-1+e^{-Y_m/m}\}\right].
\]
As $h_m\to b$, the coupling in Proposition~\ref{derivative} makes
the selections identical to $(\tau_b,Y_b)$ except on an event of
probability at most $2|h_m-b|$. The integrand converges in probability
to $(1-\tau_b)Y_b^2/2$. Choose a subsequence along which the
expectations tend to their lower limit, then a further subsequence
along which the integrand converges almost surely. Fatou's lemma
bounds the lower limit from below by $\E[(1-\tau_b)Y_b^2]/2$.
Let $s_m$ be the negative secant slope of $j$ between $h_m$ and $b$,
using $q(b)$ at equality. Then
\[
 j(h_m)-1-w_m=(1+s_m)(b-w_m)-s_m(h_m-w_m).
\]
Since $s_m\to q(b)$ and $m(h_m-w_m)\to b^2/2$, this proves the
first inequality in \eqref{gap}.

Finally use the area-preserving change $z=\sqrt{1-t}\,y$,
$ds=dt/\sqrt{1-t}$. The time horizon becomes two and the loss
$(1-t)y^2/2$ becomes $z^2/2$. Allow the observer to pay $M_0>0$
at the horizon. The optimal value with duration $s$ satisfies
\[
 v'(s)=-\int_0^{\sqrt{2v(s)}}(v(s)-z^2/2)\dd z
       =-\frac{2\sqrt2}{3}v(s)^{3/2},\qquad v(0)=M_0 .
\]
Only the bounded strip $z\le\sqrt{2M_0}$ matters, so first-arrival
conditioning suffices. Every compulsory rule costs at least
$v(2)=(M_0^{-1/2}+2\sqrt2/3)^{-2}$. Let $M_0\to\infty$ to obtain
$9/8$. Since $b^2/2>9/8$, the last fraction in \eqref{gap} increases
with $q(b)$. Since $1<b<p_{\rm U}$, Theorem~\ref{main} and
\eqref{qs} give the lower comparison
\[
 \frac{9/8+0.273985695736\,(1.682934045841)^2/2}
      {1+0.273985695736}>1.18761 .
\]
\end{proof}

The estimate concerns the scaled first decision. It does not give
an asymptotic expansion for the optimal expected rank, nor does it
establish that $m(b-w_m)$ has a finite limit.

\appendix
\section{Control of the two tails}\label{tail}
\subsection{Large offers before reciprocal time sixteen}
Put $\lambda=v-1$.
Above height four only $1\le v\le16$ needs an allowance. Since $\Delta_{\rm ref}(H,x)\le\Delta_{\rm ref}(H,4)-(x-4)$, apply $u_+\le e^{9u-1}/9$. For $p=.4,.5,\ldots,3.9$ set $f_p=.1(1-e^{-3\min(p,2)})$. The Poisson exponential formula gives
\[
 \log\E e^{9\Delta_{\rm ref}(H,4)}
 \le -9\frac{31}{12}+\sum_p f_p(1.86/p-1)_+
 +\lambda\left(4\sum_{j\ge1}\frac{(.75)^j}{j!(2j-1)}-\sum_p f_p\right).
\]
Here the finite sum is below $1.337$ and the parenthesis below $-.039$ by summing through 32 and bounding the remainder by twice the next numerator term. Integration in $x$ supplies another factor $1/9$ and $\int_1^{16}s(v)\,\dd v/v\le1/1.74$. This costs less than $10^{-12}$.

For the negative part of the exponent use the intervals
$[p,p+.1)$ below four, the lower intensity
$\lambda-(1.86/p-1)_+$, and $1-K(y)\ge\min(p,2)/3$ there.
Above four, termwise integration of $e^{12/y^2}-1$ gives the positive
series. This explains the two bounds used in the exponential estimate.

\subsection{The final time intervals}
Write $\beta=B(v)$ for the scaled threshold on the current step.
On successive dyadic intervals starting at $a=128\cdot2^i$ take
the constant threshold $\beta$ and the auxiliary parameters $\theta,p$ below.
The final column of parameters applies from $32768$ to infinity.
\[
\begin{array}{c|rrrrrrrrr}
 i&0&1&2&3&4&5&6&7&8\\ \hline
 1000\beta&1888&1919&1941&1957&1968&1977&1983&1988&1992\\
 1000\theta&138&100&72&52&38&27&20&14&10\\
 100p&88&91&93&95&96&97&98&98&99
\end{array}
\]
In particular $B(v)$ is nondecreasing, $\rho_v(y)=\lambda=v-1$
for $y\ge \beta$ and
$0\le\lambda-\rho_v(y)\le(\beta/y-1)_+$.

\paragraph{Rejections.}
Apply the proof of Proposition~\ref{energy} with lower limit $\beta$ and
omit the two subtractions. The resulting bound on this part of the
integral at $v$ is $\E Z(2)^2/(2v)$.
Since $1.86\le B(w)\le \beta$ for $2\le w\le v$, this yields the bound
$5/27-\delta/v$, where
\[
 \delta=\frac5{27}+\frac{1.86^3(1-4/a^2)}{108}
                 -\frac{(\beta^2-1)^2}{72},\qquad
 H(r)=\frac5{27\beta}-\frac{\delta}{r(1+\beta)}.
\]
The strip contribution is at most
$s(a)\{H(a)-2^{-\beta}H(2a)\}$, omitting the subtraction on the final strip.

\paragraph{Acceptances.}
For $x<\beta$ let $T_x$ be the sum of the actual old points below $x$.
Discard the old points in $[x,\beta)$ and move the rejected offer to $\beta$.
The optimal contribution of all old points alone is a lower bound
on their cost, to which we may add $V$ for the fresh rank.
For a finite list of heights $y_1\le y_2\le\cdots$, the minimal
expected number below the chosen point descends from the list size
with speed $\sum_i y_i\min(1,(w-i+1)_+)$ at level $w$.
This follows by conditioning on the first offer below the largest
height. For an infinite list we use increasing truncations as lower bounds.
Subtract the number of points below $x$ from the level.
The target $1+x-V$ is below one.
Above one the time needed to descend to one is at least
\[
 \int_0^\infty\frac{dz}
 {T_x+\beta+\beta z+\lambda^{-1}\sum_{i\ge0}(z-i)_+E_i}
 \ge\frac{6\lambda}{Q},\qquad
 Q=\beta\lambda+2(T_x+\beta)/\beta+\sum_{i\ge0}w_i E_i ,
\]
where $E_i$ are independent unit exponentials from the upper spacings
and $w_i=(1+i/(\beta\lambda))^{-2}$. The inequality follows by
Cauchy--Schwarz applied to $\int_0^\infty(z+\beta\lambda)^{-2}\,dz$.
The speed below one is at most $T_x+\beta$. Hence the acceptance
residual is bounded by $(T_x+\beta)(Q-6\lambda)_+/(6\lambda)$.

Set $Y=Q-6\lambda$, $g(y)=e^{2\theta y/\beta}-1$ and
\begin{align*}
 F&=(\beta-6)\theta+\int_0^\beta g(y)\,dy+
       \beta\sum_{n\ge1}\frac{\theta^n}{n(2n-1)},&
 M&=\int_0^\beta y e^{2\theta y/\beta}\,dy,\\
 C&=\frac{\exp\{\theta(2-1.86^2(1-2/a)/\beta)\}}{1-\theta},&
 P&=e^{2p\theta}-1,\qquad \gamma=1/p-1 .
\end{align*}
The mass of the tilted measure $(T_x+\beta)e^{\theta Y}\,d\mathbb P$
is at most
\[
 C(\beta+\lambda M)
 \exp\{\lambda F-(\lambda-\gamma)P(\beta-\max(x,p\beta))\}.
\]
Indeed $\sum_i w_i^n\le1+\beta\lambda/(2n-1)$.
In the Poisson exponent we save
$\int_0^\beta g(y)(\lambda-\rho_v(y))\,dy\ge2\theta D_1(v)/\beta$
and $\int_x^\beta g(y)\rho_v(y)\,dy$.
The factor $T_x$ is handled by insertion.

\paragraph{A density estimate under the tilt.}
For $x\ge p\beta$ normalise the tilted measure to a probability.
The law of $Y$ is a mixture of translates of its law under the
exponential tilt alone, by Poisson insertion for $T_x$.
Put $u_0=1/10$, $l=a-1$ and
\[
 k=\frac{11}{6}\left(\frac{p^3-u_0^3}{3}
                +\theta\frac{p^4-u_0^4}{2}\right),\qquad
 A_0=\beta\{(l-9)k+7l/48\}.
\]
For frequency $u$, the negative log modulus of the Poisson
characteristic function is at least
\[
 \beta(l-9)\int_{u_0}^p(1+2\theta z)(1-\cos(2uz))\,dz .
\]
For $|u|\le1/2$ the integral is at least $ku^2$, since
$1-\cos r\ge11r^2/24$ for $|r|\le1$.
For $1/2\le|u|\le\pi/(2p)$ use monotonicity up to $\pi$ to get
$k/4$. Beyond this range drop the linear term and use
$p-u_0-1/|u|\ge p/3-u_0\ge k/4$.
The spacing factors have moduli
$(1+u^2w_i^2/(1-\theta w_i)^2)^{-1/2}$.
For $|u|\le1/2$ their product is at most
$\exp(-7\beta l u^2/48)$ by $\log(1+r)\ge7r/8$ for $0\le r\le1/4$
and $\sum w_i^2\ge \beta\lambda/3$.
At larger frequencies use the first two factors, with product at
most $(1+.81u^2)^{-1}$, and bound the remaining product at $1/2$.
Consequently the full modulus is bounded by
$e^{-A_0u^2}$ for $|u|\le1/2$ and
$1.8e^{-A_0/4}/(1+.81u^2)$ outside, since removing two terms
in the small-frequency exponent at $1/2$ costs a factor at most
$\exp(7/32)<1.8$.
Fourier inversion therefore bounds the density by
\[
 D=\frac{1}{2\sqrt{3 A_0}}+e^{-A_0/4}.
\]
Thus the normalised expectation of $Y_+e^{-\theta Y}$ is at most
$D/\theta^2$ for $x\ge p\beta$ and $1/(e\theta)$ elsewhere.

\paragraph{Integration in time.}
Integrating the two height ranges and then time bounds the acceptance
residual on this strip by $s(a)L$, with
\begin{align*}
 I&=\frac{D}{\theta^2P(1-\gamma/l)}
   +\frac{l\beta p}{e\theta}\exp\{-P\beta(l-\gamma)(1-p)\},\\
 L&=\frac{C(\beta/l+M)I e^{lF}}{6l(1+\beta-aF)} .
\end{align*}
Here $lP\beta(1-p)\ge1$ makes $\lambda e^{-P\beta\lambda(1-p)}$
decreasing. Use $l/\lambda\le a/v$, $F<0$ and
$v-a\ge a\log(v/a)$, extending the upper envelope to infinity.

Two directed calculations enclose the resulting sums. One bounds
the positive series by geometric remainders and uses integer
bisection for powers. The other reduces exponential arguments
to absolute value at most $1/8$, uses rational polynomials, and
squares with directed rounding at scale $10^{36}$. In particular
$M=\beta^2\sum_{j\ge0}(2\theta)^j/(j!(j+2))$ has only positive
terms. Including the allowance for large offers, the second
calculation gives $12\,206\,284\,324\,978$ units of $10^{-18}$.
We retain the larger upper estimate of $12\,206\,284\,324\,979$
units in the proof of Theorem~\ref{main}.

\section*{Acknowledgement and statement of collaboration}
I thank Alexander Gnedin for the talk that prompted this investigation.
This paper is the result of a collaboration between the author and
ChatGPT 6.3 Astra. I proposed applying stochastic transport calculus
to Robbins' problem and directed the investigation. The collaboration
included developing and scrutinising the mathematical arguments,
writing and testing the numerical programs, and preparing the text.
I thank sinana for sharing the method for pooling histories and the
programs that implement it \cite{Z}.

\end{document}